\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=25mm,bottom=25mm,left=27mm,right=27mm,
            headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{193D65}
\definecolor{sea}{HTML}{006968}
\definecolor{soft}{HTML}{4D6174}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
  bookmarksdepth=2,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
  pdfdisplaydoctitle=true,pdftitle={The two tails of Dirichlet L-functions of fixed order}]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.6em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{1.55em plus .4em minus .2em}{.65em}
\titlespacing*{\subsection}{0pt}{1.1em plus .25em minus .15em}{.4em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\PX}{\Prob_X}
\newcommand{\EX}{\E_X}
\newcommand{\Pp}{\mathcal P_g}
\newcommand{\Tt}{\mathcal T_g}
\newcommand{\Ff}{\mathcal F_g}
\newcommand{\LL}{\mathcal L}

\newcommand{\oo}{\mathfrak q}
\newcommand{\pp}{\mathfrak p}
\newcommand{\N}{\mathrm N}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\norm}[1]{\left\|#1\right\|_{\mathrm A}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\renewcommand{\author}[2][]{\gdef\shortauthor{#1}\gdef\paperauthor{#2}}
\newcommand{\address}[1]{\gdef\paperaddress{#1}}
\newcommand{\email}[1]{\gdef\paperemail{#1}}
\author[Z. Dong]{Zikang Dong}
\address{(Zikang Dong) School of Mathematical Sciences, Soochow University, Suzhou, China}
\email{zikangdong@gmail.com}
\hypersetup{pdfauthor={\paperauthor}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Two tails of Dirichlet $L$-functions
of fixed order\par}
\medskip{\large\scshape\paperauthor\par}
\end{center}
\begin{abstract}
We study the upper and lower tails of $|L(\sigma,\chi)|$ for primitive
characters of fixed order $g$ and conductor in $(X,2X]$. For even
$g\ge4$ we pair the thresholds using the extrema of the local Euler
factors. At upper threshold $\e^V$ the logarithm of the lower-to-upper
tail ratio in the strip $1/2<\sigma<1$ has the form
\[
 c_{g,\sigma}V\left(1-\frac{b_{g,\sigma}}{\log V}
                 +o\left(\frac1{\log V}\right)\right),
 \qquad 0<c_{g,\sigma}<2,\quad b_{g,\sigma}>0 .
\]

For $g=4$ we obtain $c_{4,\sigma}=2(1-\sigma)/\sigma$ and
$b_{4,\sigma}=1$. In the strip the unconditional range is $5/7<\sigma<1$
for the full quartic family. It extends to $2/3<\sigma<1$ for
prime conductors and for odd conductors with all local components
of order four. For prime conductors we obtain the ratio throughout
$V\le c_\sigma(\log X)^{(1-\sigma)/2}/(\log_2 X)^{(1+\sigma)/2}$.
For the full family we find a negative term of order $1/\log X$
in the mean of $\chi(4)$ and evaluate the change in the second
term when the conductor is restricted to odd integers. For orders
three and six we obtain both logarithmic rates unconditionally
for $7/10<\sigma<1$ in all three families.

At $\sigma=1$ and upper threshold $\e^\gamma\tau$, the coefficient
of $\tau^{-2}$ in the logarithmic ratio vanishes for $g=4$ and
is positive for even $g\ge6$. The cubic coefficient is positive
for every even $g\ge4$. For prime conductors we obtain both
logarithmic rates unconditionally up to
$\tau=\tfrac12(\log_2 X+\log_3 X)-C$. When $4\mid g$ the error
in the logarithmic ratio is
$O_g(\tau^{-4}+\tau\e^\tau/(\log_2 X)^2)$ for
$\tau\e^\tau\le c_g(\log_2 X)^2$. In particular the cubic term
is resolved if $\tau^4\e^\tau=o((\log_2 X)^2)$.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 11M06. Secondary 11R42, 11L40, 60F10.}\par
\noindent{\small\textit{Keywords.} Dirichlet characters, large deviations,
random Euler products, Kummer extensions.}
\medskip
\tableofcontents
\clearpage
\section{Introduction}\label{sec:intro}
How do the frequencies of large and small values of a Dirichlet
$L$-function compare? For a quadratic character of prime conductor
the random Euler product suggests a simple answer. If
$U_p$ are independent random signs, then
\[
 \prod_p(1-U_p p^{-\sigma})^{-1}
 \prod_p(1+U_p p^{-\sigma})^{-1}=\zeta(2\sigma),
 \qquad \sigma>1/2.
\]
Thus the probabilities of exceeding $y$ and of falling below
$\zeta(2\sigma)/y$ are equal in this model. For characters of even
order $g\ge4$ the distribution of a uniform $g$th root of unity
still admits a change of sign. Its square, however, is no longer
constant. We shall see that this distinction determines the ratio
of the two tails.

\subsection{Families and ranges}
Let $g\ge2$ be fixed. Write $q_\chi$ for the conductor of a primitive
Dirichlet character $\chi$ and write $\chi_p$ for its component at
$p\mid q_\chi$. We give equal weight to the characters in any one of
the following families.
\begin{align*}
 \Ff(X)&=\{\chi\ \text{primitive}: X<q_\chi\le 2X,\ \ord\chi=g\},\\
 \Pp(X)&=\{\chi\in\Ff(X): q_\chi\ \text{prime}\},\\
 \Tt(X)&=\{\chi\in\Ff(X): (q_\chi,g)=1,\
                \ord\chi_p=g\ \text{for every }p\mid q_\chi\}.
\end{align*}
Berg, Ryan and Young \cite{BRY} call characters satisfying the local
order condition \emph{totally order $g$}. The conductors in $\Tt(X)$
are squarefree. For $g=4$ and odd conductor the local condition says that $\chi^2$
is primitive modulo $q_\chi$. For prime $g$ the local order condition is automatic.
We also treat $\Ff$ for composite $g$, with a different local
law and a shorter comparison range. In Proposition~\ref{prop:fullquartic}
we show that the average of $\chi(4)$ over $\mathcal F_4(X)$ is
asymptotic to $-\kappa_{\rm ar}/\log X$ for an explicit $\kappa_{\rm ar}>0$.
Restricting the conductor to odd integers multiplies the leading
coefficient by $7/4$. We also determine the difference between the
two shifts in the denominators.

Write $\PX$ and $\EX$ for probability and expectation in the chosen
family. Put $N=\log X$, let $\log_j$ denote the $j$-fold iterated
natural logarithm, and set
\[
 \sigma_g=
 \begin{cases}
 1/2&g=2,\\
 7/10&g=3,6,\\
 2/3&g=4,\ \text{in }\mathcal T_4,\mathcal P_4,\\
 5/7&g=4,\ \text{in }\mathcal F_4,\\
 103/135&\text{otherwise}.
 \end{cases}
\]
Here and below $\sigma$ is fixed. We use $\sigma_g$ for the
threshold in the chosen family. Only $\sigma_4$ depends on this
choice. For $g=3,4,6$, fixed $\sigma_g<\alpha<1$ and fixed $B>0$,
Lemma~\ref{lem:qzeros} bounds the total number of zeros, counted
with multiplicity, in $\re s\ge\alpha$, $|\im s|\le(\log X)^B$ by
$O_{\alpha,B}(X^{1-(\alpha-\sigma_g)/2})$. The two quartic bounds
reflect the possible loss of conductor on squaring $\chi$.
Each row of Table~\ref{tab:range} specifies a family, a hypothesis
and a comparison parameter $R$. In the conditional rows we assume
GRH for the finite order Hecke characters arising from
$K(n^{1/g})/K$, including the trivial character, where $n\ge1$ is
an integer and $K=\Q(\zeta_g)$ with $\zeta_g=\e^{2\pi i/g}$.
When $1/2<\sigma\le\sigma_g$ we assume in addition GRH for the
Dirichlet $L$-functions in the family. For $\Ff$ of composite order
only the latter hypothesis is needed. We refer to these hypotheses
collectively as GRH.
\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Family & Order & Hypothesis & Real part & $R$\\
\midrule
$\Pp,\ \Tt$ & any $g$ & GRH & $1/2<\sigma\le1$ & $N\log N$\\
$\Ff$ & prime $g$ & GRH & $1/2<\sigma\le1$ & $N\log N$\\
$\Tt$ & any $g$ & unconditional & $\sigma_g<\sigma\le1$ & $N$\\
$\Ff$ & prime $g$ & unconditional & $\sigma_g<\sigma\le1$ & $N$\\
$\Ff$ & composite $g$ & unconditional & $\sigma_g<\sigma\le1$ & $\log N\log_2 N$\\
$\Ff$ & composite $g$ & GRH & $1/2<\sigma\le1$ & $\log N\log_2 N$\\
$\Pp$ & odd $g$ & unconditional & $\sigma_g<\sigma\le1$ & $\sqrt{N\log N}$\\
$\Pp$ & even $g$ & unconditional & $\sigma_g<\sigma\le1$ & $\log N$\\
\bottomrule
\end{tabular*}
\caption{Ranges for comparison with random Euler products.
For $g=3,6$ use $\sigma_g=7/10$. For $g=4$ use $\sigma_4=2/3$ in
$\mathcal T_4,\mathcal P_4$ and $\sigma_4=5/7$ in $\mathcal F_4$.}
\label{tab:range}
\end{table}

In particular, for $\mathcal T_2$ and $\mathcal F_2$ the
unconditional comparison holds for every fixed $1/2<\sigma\le1$.
For even order and prime conductor, Theorem~\ref{thm:primerates}
extends the unconditional range for the two logarithmic rates.
Theorem~\ref{thm:primepaired} gives longer ranges for the paired
ratio when $4\mid g$.

Constants in the estimates below may depend on $g$ and $\sigma$.
In each row the constants $c>0$ and $C>0$ in the ranges may be
taken sufficiently small and sufficiently large, respectively.
For $\sigma<1$ the rows with $R=N\log N$ reach a positive multiple of
\[
 \frac{R^{1-\sigma}}{\log R}
 \sim\frac{(\log X)^{1-\sigma}}{(\log_2 X)^\sigma}.
\]
At $\sigma=1$ the corresponding upper endpoint is
$\log_2 X+\log_3 X-C$.

\subsection{Two rates in the strip}
Let $U$ be uniform on the $g$th roots of unity $\mu_g$. Write
\[
 f_\pm(t)=\log\E\exp(\pm t\re U),\qquad
 A_\pm=A_\pm(g,\sigma)=\int_0^\infty f_\pm(t)
                        \frac{\dd t}{t^{1+1/\sigma}} .
\]
Both integrals are positive and finite for $1/2<\sigma<1$.
Indeed $f_\pm(t)\ll\min(t^2,t)$ for $t>0$. Put $Y_\chi=\log|L(\sigma,\chi)|$
with $\log0=-\infty$.

\begin{theorem}\label{thm:strip}
In each row of Table~\ref{tab:range} with $1/2<\sigma<1$, uniformly
as $V\to\infty$ with
\begin{equation}\label{eq:Vrange}
 V\le c R^{1-\sigma}/\log R ,
\end{equation}
we have
\begin{equation}\label{eq:strip}
 -\log\PX(\pm Y_\chi>V)
 =(1-\sigma)V
 \left(\frac{\sigma^2 V\log V}{(1-\sigma)A_\pm}\right)^{\sigma/(1-\sigma)}
 \left(1+O\left(\frac{\log_2 V}{\log V}\right)\right).
\end{equation}
For odd $g$ we have $A_+>A_-$. For even $g$ we have $A_+=A_-$.
\end{theorem}

In particular, at the reciprocal thresholds $\e^V$ and $\e^{-V}$,
the ratio of the negative logarithms of the lower and upper tail
probabilities tends to $(A_+/A_-)^{\sigma/(1-\sigma)}$. For even
$g$ the error in \eqref{eq:strip} is much larger than the difference
we wish to measure. We compare the local factors before locating the
two saddle points separately.

\subsection{The ratio for even orders}
Suppose $g\ge4$ is even. For $\Ff$ put $E_g=\varnothing$.
For $\Pp$ and $\Tt$ put
\[
 E_g=\{p\mid g:p\equiv1\pmod4\}\quad\text{if }g\equiv2\pmod4,
 \qquad E_g=\varnothing\quad\text{if }4\mid g .
\]
For $1/2<\sigma\le1$ put
\begin{equation}\label{eq:C}
 m_g=2^{|E_g|},\qquad
 C_{g,\sigma}=\zeta(2\sigma)
 \prod_{p\in E_g}
 \frac{1+p^{-\sigma}}
      {(1+2p^{-\sigma}\cos(2\pi/g)+p^{-2\sigma})^{1/2}}.
\end{equation}
The factor $C_{g,\sigma}$ pairs the largest and smallest possible
local moduli. The integer $m_g$ counts the minimizers at primes
dividing $g$. We prove both assertions in Lemma~\ref{lem:extrema}.

Write
\[
 \Phi_X(V)=\PX(|L(\sigma,\chi)|>\e^V),\qquad
 \Psi_X(V)=\PX(|L(\sigma,\chi)|<C_{g,\sigma}\e^{-V}).
\]
The positive constant in the ratio is
\begin{equation}\label{eq:J}
 G_g(t)=\frac{\E[(1-\re(U^2))\e^{t\re U}]}{\E\e^{t\re U}},
 \qquad J_{g,\sigma}=\int_0^\infty G_g(t)t^{1-1/\sigma}\dd t.
\end{equation}
In fact $G_g(0)=1$ and $G_g(t)\ll_g\e^{-c_g t}$ for $t\ge0$.
Let $J_{g,\sigma,j}$ denote the same integral with the additional
factor $(\log t)^j$. In the strip put $a=1/\sigma$ and define
\[
 c_{g,\sigma}=\frac{J_{g,\sigma}}{aA_+(g,\sigma)},\qquad
 b_{g,\sigma}=(a-1)\frac{\dd}{\dd a}\log c_{g,1/a}.
\]
At $\sigma=1$ use the two probability densities
$f_+''(t)$ and $G_g(t)/J_{g,1}$ on $(0,\infty)$. Write $\mu$ and
$v_*$ for the mean and variance of $\log t$ under the first density.
Define
\[
 \kappa_g^*=\int_0^\infty G_g(t)(\log t-\mu)\dd t,\qquad
 \lambda_g^*=\int_0^\infty G_g(t)
             \left((\log t-\mu)^2-\tfrac12 v_*\right)\dd t .
\]

\begin{theorem}\label{thm:ratio}
Let $g\ge4$ be even and choose any applicable row of Table~\ref{tab:range}.
\begin{enumerate}
\item[(i)] For $1/2<\sigma<1$ and $V\to\infty$ in \eqref{eq:Vrange},
\begin{equation}\label{eq:ratio}
 \log\frac{\Psi_X(V)}{\Phi_X(V)}
 =c_{g,\sigma}V\left(1-\frac{b_{g,\sigma}}{\log V}
     +O\left(\frac{\log_2 V}{(\log V)^2}\right)\right).
\end{equation}
\item[(ii)] For $\sigma=1$, $V=\gamma+\log\tau$, where $\gamma$
is Euler's constant, and $\tau\to\infty$ with $\tau\le\log R-C$,
\begin{equation}\label{eq:ratio1}
 \log\frac{\Psi_X(V)}{m_g\Phi_X(V)}
 =\frac{J_{g,1}}{\tau}+\frac{\kappa_g^*}{\tau^2}
       +\frac{\lambda_g^*}{\tau^3}
       +O_g\left(\frac{1}{\tau^4}+\frac{\e^\tau}{R}\right).
\end{equation}
\end{enumerate}
\end{theorem}

For example, exponentiation of \eqref{eq:ratio1} gives
\[
 \frac{\Psi_X(V)}{\Phi_X(V)}
 =m_g\left(1+\frac{J_{g,1}}{\tau}
       +\frac{J_{g,1}^2/2+\kappa_g^*}{\tau^2}
       +O_g\left(\tau^{-3}+\frac{\e^\tau}{R}\right)\right).
\]
The ratio tends to $m_g$ if $\e^\tau=o(R)$. The expansion through
order $\tau^{-j}$ has error $o(\tau^{-j})$ whenever
$\tau^j\e^\tau=o(R)$, for $1\le j\le3$. At the endpoint $\tau=\log R-C$ the error
$\e^\tau/R=\e^{-C}$ need not tend to zero.
For $g=10$ in the prime conductor family the factor at $5$ gives
\[
 m_{10}=2,\qquad C_{10,1}=\zeta(2)
  \frac{1+1/5}{(1+2\cos(\pi/5)/5+1/25)^{1/2}} .
\]
These values apply to $\mathcal P_{10}$ and $\mathcal T_{10}$.
For $\mathcal F_{10}$ we have $m_{10}=1$ and $C_{10,1}=\zeta(2)$.
Admitting components of smaller order changes both the natural
lower threshold and the limiting ratio.

\subsection{Large and small values at one}
The least real part of a $g$th root of unity is $-b_g$, where
\[
 b_g=\begin{cases}1&2\mid g,\\ \cos(\pi/g)&2\nmid g.\end{cases}
\]
For even $g$ write $C_g=C_{g,1}$, with $C_2=\zeta(2)$. For odd $g$ set
\[
 C_g=\prod_p (1-1/p)^{-b_g}
       (1+2b_g/p+1/p^2)^{-1/2}.
\]
The linear terms cancel in the logarithm, and the product converges.
Define $h_+(t)=f_+(t)$ and $h_-(t)=f_-(t/b_g)$. Let
\begin{equation}\label{eq:D}
 D_\pm=\int_0^1 h_\pm'(t)\frac{\dd t}t+
         \int_1^\infty (h_\pm'(t)-1)\frac{\dd t}t .
\end{equation}
Both derivatives vanish at the origin and tend exponentially to $1$
at infinity.

\begin{theorem}\label{thm:one}
For $\sigma=1$ in Table~\ref{tab:range}, uniformly as $\tau\to\infty$
with $\tau\le\log R-C$, we have
\begin{align}
 -\log\PX(|L(1,\chi)|>\e^\gamma\tau)
 &=\frac{\e^{\tau-D_+}}{\tau}\big(1+O_g(\tau^{-1})\big),
 \label{eq:upper1}\\
 -\log\PX\big(|L(1,\chi)|<C_g(\e^\gamma\tau)^{-b_g}\big)
 &=\frac{\e^{\tau-D_-}}{\tau}\big(1+O_g(\tau^{-1})\big).
 \label{eq:lower1}
\end{align}
For each sign separately, the quotient of the arithmetic probability
by the corresponding random Euler product probability is
$1+O_g(\e^\tau/R)$ and lies between $1/2$ and $2$.
\end{theorem}

For instance, $b_3=1/2$ and $C_3=\sqrt{\zeta(3)}$.
The substitution $\tau=u^2$ in the lower tail gives the exponent
$\e^{u^2-D_-}/u^2$ at the threshold
$\sqrt{\zeta(3)}\e^{-\gamma/2}/u$. In particular the parameter of the
lower tail in \eqref{eq:lower1} is the square of the parameter used
in \cite{DDLL} for the cubic family.

\subsection{Quartic characters}
For $g=4$ the paired thresholds are $\e^V$ and $\zeta(2\sigma)\e^{-V}$,
since $C_{4,\sigma}=\zeta(2\sigma)$ and $m_4=1$. Put
\[
 \beta_4=\frac43+\frac{\pi^2}{4}-2(\log 2)^2-2\gamma_1-\gamma^2
       =2.6522821729\ldots,
\]
where $\zeta(1+s)=1/s+\gamma-\gamma_1s+O(s^2)$ near $s=0$.

\begin{corollary}\label{cor:quartic}
Let $\chi$ range over $\mathcal T_4(X)$, $\mathcal P_4(X)$ or
$\mathcal F_4(X)$ in an applicable row of Table~\ref{tab:range}.
For $1/2<\sigma<1$ and $V\to\infty$ in \eqref{eq:Vrange} we have
\begin{equation}\label{eq:qstrip}
 \log\frac{\Psi_X(V)}{\Phi_X(V)}
 =\frac{2(1-\sigma)}{\sigma}V
 \left(1-\frac1{\log V}
       +O_\sigma\left(\frac{\log_2 V}{(\log V)^2}\right)\right).
\end{equation}
For $\sigma=1$ put $V=\gamma+\log\tau$. As $\tau\to\infty$
with $\tau\le\log R-C$ we have
\begin{equation}\label{eq:qedge}
 \frac{\Psi_X(V)}{\Phi_X(V)}
 =1+\frac2\tau+\frac2{\tau^2}+\frac{\beta_4}{\tau^3}
    +O\left(\frac1{\tau^4}+\frac{\e^\tau}{R}\right).
\end{equation}
\end{corollary}

The error in \eqref{eq:qedge} is $o(\tau^{-3})$ if
$\tau^3\e^\tau=o(R)$, and is $O(\tau^{-4})$ if
$\tau^4\e^\tau\ll R$. At $\tau=\log R-C$ the term $\e^\tau/R$
equals $\e^{-C}$, so the displayed error alone does not imply
that the ratio tends to one there.

The unconditional ranges in Corollary~\ref{cor:quartic} are
\[
\begin{array}{@{}lll@{}}
 \toprule
 \text{Family}&\text{Range}&R\\
 \midrule
 \mathcal T_4&2/3<\sigma\le1&\log X\\
 \mathcal P_4&2/3<\sigma\le1&\log_2 X\\
 \mathcal F_4&5/7<\sigma\le1&\log_2 X\log_3 X\\
 \bottomrule
\end{array}
\]
For $\mathcal P_4$, Theorem~\ref{thm:primepaired} also gives
\eqref{eq:qstrip} unconditionally for
\[
 V\le c_\sigma\frac{(\log X)^{(1-\sigma)/2}}
                        {(\log_2 X)^{(1+\sigma)/2}},
 \qquad 2/3<\sigma<1 .
\]
Under GRH we may take $R=\log X\log_2 X$ for the first two
families throughout $1/2<\sigma\le1$. For the full family GRH
extends the range of $\sigma$ with $R$ unchanged. The restriction
on $R$ for the estimate of individual averages is explained in
Section~\ref{sec:bias}.
The proof in Section~\ref{sec:quarticproof} explains why the term
of order $\tau^{-2}$ cancels in the logarithm of the ratio.

\subsection{Signs and the range for prime conductors}
The cancellation in the quartic case characterizes order four among
the even orders covered by Theorem~\ref{thm:ratio}.

\begin{theorem}\label{thm:signs}
For each even $g\ge4$, the function $a\mapsto c_{g,1/a}$ increases
strictly from $0$ to $2$ on $1<a<2$, with positive derivative
throughout. In particular $b_{g,\sigma}>0$. At the endpoint,
\[
 4\log g-4<J_{g,1}<4\log g-2,\qquad
 \kappa_4^*=0,\qquad \kappa_g^*>0\quad(g\ge6,\ 2\mid g).
\]
Moreover $\lambda_g^*>0$ for every even $g\ge4$.
\end{theorem}

For $\Pp$ the obstruction to extending the last row of
Table~\ref{tab:range} is a possible real zero of a quadratic
Hecke $L$-function. Its contribution to the logarithmic rates
can be estimated uniformly.

\begin{theorem}\label{thm:primerates}
For $\Pp(X)$ of any fixed order $g\ge2$, put $R_*=\sqrt{N\log N}$.
Unconditionally, for $\sigma_g<\sigma<1$, \eqref{eq:strip} holds
with $R=R_*$ in \eqref{eq:Vrange}. At $\sigma=1$ both
\eqref{eq:upper1} and \eqref{eq:lower1} hold unconditionally for
$\tau\to\infty$ with
\[
 \tau\le\log R_*-C=\tfrac12(\log_2 X+\log_3 X)-C.
\]
\end{theorem}

For odd orders the relative comparison with the model holds
throughout this range. For even orders Theorem~\ref{thm:primerates}
concerns the negative logarithms of the probabilities. When
$4\mid g$ the symmetry proved in Section~\ref{sec:pairedprime}
also allows us to compare the probabilities with one another.

\begin{theorem}\label{thm:primepaired}
Suppose $4\mid g$ and take prime conductors. The following
assertions hold unconditionally.
\begin{enumerate}
\item[(i)] For $\sigma_g<\sigma<1$, \eqref{eq:ratio} holds with
$R=R_*=\sqrt{N\log N}$ in \eqref{eq:Vrange}. In particular this
applies to \eqref{eq:qstrip}.
\item[(ii)] For $\sigma=1$, $V=\gamma+\log\tau$ and $\tau\to\infty$
with $\tau\e^\tau\le c_g(\log N)^2$ we have
\begin{equation}\label{eq:pairededge}
 \log\frac{\Psi_X(V)}{\Phi_X(V)}
  =\frac{J_{g,1}}{\tau}+\frac{\kappa_g^*}{\tau^2}
      +\frac{\lambda_g^*}{\tau^3}
      +O_g\left(\tau^{-4}+\frac{\tau\e^\tau}{(\log N)^2}\right).
\end{equation}
\end{enumerate}
\end{theorem}

The remainder in \eqref{eq:pairededge} is $o(\tau^{-3})$ if
$\tau^4\e^\tau=o((\log_2 X)^2)$ and $O(\tau^{-4})$ if
$\tau^5\e^\tau\ll(\log_2 X)^2$. The proof compares the two
corrections even when neither individual tail is known to be
asymptotic to its unmodified model. In particular, for prime
conductors the quartic formula \eqref{eq:qedge} holds up to
$\tau\le2\log_3 X-\log_4 X-C$ with the error in
\eqref{eq:pairededge}. At this upper endpoint the second term of
the error bound tends to $2\e^{-C}$. The cubic term is resolved,
for example, throughout
\[
 \tau\le 2\log_3 X-4\log_4 X-\omega(X),\qquad
 \omega(X)\to\infty,\qquad \tau\to\infty .
\]

\subsection{Earlier work and outline}
Granville and Soundararajan \cite{GS} compared the distribution of
$L(1,\chi_d)$ for fundamental discriminants with a random Euler
product. Lamzouri \cite{LE,LS} developed this method for other
families both at the edge of the strip and in its interior.
Dong, Wang and Zhang \cite{DWZ} studied the distribution over
characters of a fixed prime modulus. The order constraint changes
the distribution of the local factors. It also changes the
orthogonality relations available for the moment calculation.

Darbar, David, Lal\'in and Lumley \cite[Theorems 1.3 and 1.4]{DDLL}
studied primitive cubic characters of conductor at most $X$ coprime
to $3$. This is the cumulative version of $\mathcal T_3$. Their
upper and lower parameters are $\tau$ and $\sqrt{\tau}$ in our
notation. A change of variables in \cite[(4.7) and (4.8)]{DDLL} gives
$C_{\max}=D_++\log 2$ and $C_{\min}=D_-$. Their unconditional range is
$\tau\le\log_2 X-\log_3 X-\log_4 X-2$, with relative errors
$O(\tau^{-1/2})$ and $O(\tau^{-1/4})$ in the two negative logarithms.
Theorem~\ref{thm:one} and Remark~\ref{rem:upto} give the range
$\tau\le\log_2 X-C$ and error $O(1/\tau)$ for both signs.

Under Hecke GRH, \cite[Theorem~1.4]{DDLL} reaches
$\log_2 X+\log_3 X-\log_2 A+O(1)$ with an additional $O(1/A)$
in the relative errors. To obtain asymptotics from that estimate
one lets $A$ tend to infinity. Our relative errors in the negative
logarithms tend to zero up to $\log_2 X+\log_3 X-C$ with $C$ fixed.
Lamzouri \cite{LF,LL} proved existence results for large values of
$L$-functions of any fixed order.

The quadratic cases provide a comparison with earlier results.
For fundamental discriminants at $1$, Dong and Wang \cite{DW}
obtain the larger unconditional comparison parameter
$\log X\log_3 X$ and evaluate the first correction to the tail ratio.
For quadratic characters of general and prime conductor, Dong, Feng
and Wang \cite[Theorems 4 and 5]{DFW} give a discrepancy estimate
uniform up to $\sigma=1$ and a relative comparison of the two tails
in the strip under GRH. In their quadratic model only a zero value of
$U_p$ breaks the local product identity. For even $g\ge4$ the term
$1-\re(U_p^2)$ already contributes on the nonzero roots at ordinary
primes. This changes the ratio even for prime conductors.

Section~\ref{sec:models} describes the joint distribution at the
primes dividing $g$ and states the comparison theorem.
Sections~\ref{sec:arithmetic}--\ref{sec:tilt} prove it by combining
Kummer theory with weighted truncation and a local limit theorem.
Section~\ref{sec:rates} computes the two leading rates. The errors
in these rates are too large to recover the ratio by subtraction.
In Section~\ref{sec:ratio} we therefore compare the local logarithmic
moments before matching the saddle points. Proposition~\ref{prop:fine}
gives an additive estimate for the logarithm of the ratio.
Section~\ref{sec:signs} determines the signs by comparing two
Mellin integrals. Section~\ref{sec:primeeven} handles a possible
exceptional character. In Appendix~\ref{sec:density} we adapt the
zero-density argument of Heath-Brown \cite{HB} at logarithmic
heights to obtain the threshold $103/135$ in the general case.
For $g=3,4,6$, Appendix~\ref{sec:qzeros} combines large sieves
of Baier and Young \cite{BY}, Gao and Zhao \cite{GZ} and Heath-Brown
\cite{HBquad} with a sixth moment of a short mollifier. This
gives power savings in the number of exceptional characters and
in the total number of zeros at logarithmic heights.

\clearpage
\section{The random Euler products}\label{sec:models}
\subsection{The local laws}
For a squarefree integer $d>1$, let $\Delta_d$ be the discriminant
of $\Q(\sqrt d)$. If $g$ is odd, put $H_g=\prod_{p\mid g}\mu_g$.
If $g$ is even, let $H_g$ be the subgroup of this product defined by
\begin{equation}\label{eq:Hg}
 \prod_{p\mid d}u_p^{g/2}=1
 \quad\text{for every squarefree }d>1\text{ with }\Delta_d\mid g .
\end{equation}
For $\Pp$ and $\Tt$ the vector $(U_p)_{p\mid g}$ is uniform on $H_g$.
It is independent of the variables at primes $p\nmid g$, which are
mutually independent. At these latter primes the conditional
distribution given $U_p\ne0$ is uniform on $\mu_g$, and
\[
 \Prob(U_p=0)=\delta_p=\begin{cases}
 \dfrac{\varphi(g)}{p+\varphi(g)}
       &\text{in }\Tt\text{ if }p\equiv1\pmod g,\\[4pt]
 0&\text{otherwise}.
 \end{cases}
\]
In particular $\delta_p=0$ throughout $\Pp$.

\head{The full family}
In the model for $\Ff$ the variables $U_p$ are independent at
all primes. Conditional on $U_p\ne0$, the law is uniform on $\mu_g$,
with one exception. If $8\mid g$, the conditional law at $2$ is
uniform on $\mu_{g/2}$.
Write $r=v_p(g)$ and $d=(g,p-1)$. Then
\begin{equation}\label{eq:fullmass}
 \frac1{1-\delta_p}
 =\sum_{\eta_p}\frac1{q_{\eta_p}}
 =\begin{cases}
  1+(d-1)/p+rd(p-1)/p^2 &p>2,\\
  1 &p=2,\ r=0,\\
  (r+5)/4 &p=2,\ r\ge1,
 \end{cases}
\end{equation}
where $\delta_p=\Prob(U_p=0)$ and $\eta_p$ runs over primitive
local characters of $p$-power conductor and order dividing $g$,
including the trivial character of conductor one.

Indeed for odd $p$ there are $d-1$ such characters of conductor
$p$ and $d(p-1)p^{j-2}$ of conductor $p^j$ for $2\le j\le r+1$.
For $p=2$ and $r\ge1$ there is one of conductor $4$ and there are
$2^{j-2}$ of conductor $2^j$ for $3\le j\le r+2$. These counts
follow by differencing the numbers of characters of order dividing
$g$ on successive unit groups. There are no other nontrivial
possibilities. Section~\ref{sec:all} explains the independence
and the restriction at $2$ for composite $g$.

For prime order $g=\ell$ the law away from $\ell$ agrees with
that in $\mathcal T_\ell$, and
\begin{equation}\label{eq:wild}
 \delta_\ell=\begin{cases}
  (\ell-1)/(\ell^2+\ell-1)&\ell>2,\\
  1/3&\ell=2 .
 \end{cases}
\end{equation}
For instance $\delta_3=2/11$ in $\mathcal F_3$ and $\delta_3=0$
in $\mathcal T_3$. In $\mathcal F_4$ we have $\delta_2=3/7$ and
$\delta_p=(2+\chi_{-4}(p))/(p+2+\chi_{-4}(p))$ for odd $p$,
where $\chi_{-4}$ is the nonprincipal character modulo four.

Extend $U_p$ completely multiplicatively to $U(n)$ with $U(1)=1$.
Define
\[
 \LL_\sigma=\prod_p(1-U_pp^{-\sigma})^{-1},\qquad
 Y=\log|\LL_\sigma|=\sum_p-\log|1-U_pp^{-\sigma}|.
\]
For $\sigma>1/2$ the series of linear terms outside $p\mid g$
converges almost surely and in $L^2$, since it is centered with
summable variances. The higher powers converge absolutely. On any
compact set of complex $s$ we have, for $p\nmid g$,
\[
 \E |1-U_pp^{-\sigma}|^{-s}=1+O\big((|s|+|s|^2)p^{-2\sigma}\big)
\]
for all sufficiently large $p$. In particular the moment generating
function is entire, as follows also by applying this bound to twice
the real part of $s$ to obtain uniform integrability.

\begin{lemma}\label{lem:extrema}
Treat the primes dividing $g$ as a single block and each other
prime as a singleton. For such a block $B$ put
\[
 M_B=\prod_{p\in B}(1-p^{-\sigma})^{-1},\qquad
 m_B=\min_{\boldsymbol u\ \mathrm{in\ the\ support}}
          \prod_{p\in B}|1-u_pp^{-\sigma}|^{-1}.
\]
The maximum is $M_B$, attained only at the all-ones vector. At
$\sigma=1$ we have $\prod_B m_B M_B^{b_g}=C_g$. For even
$g\ge4$ and every $1/2<\sigma\le1$ we have
$\prod_B m_B M_B=C_{g,\sigma}$, and the block at $p\mid g$ has
exactly $m_g$ minimizing vectors.
\end{lemma}

\begin{proof}
For $x=p^{-\sigma}$ and $u\in\mu_g$, the square of the denominator
is $1-2x\re u+x^2$. At an unrestricted prime the minimum modulus
is therefore $(1+2b_g x+x^2)^{-1/2}$. An additional value $u=0$
does not change either extremum. This proves the assertion for odd
orders and for $g=2$. In the full family of even composite order
the all-ones and all-minus-ones vectors are both allowed, even
when $8\mid g$, since then $g/2$ is even. The two vectors have
equal probability by independence and conditional uniformity. This proves the claim for $\Ff$.
For $\Tt$ and $\Pp$ with $4\mid g$, the all-minus-ones vector
satisfies \eqref{eq:Hg} and is the unique minimizer.

Now write $g=2k$ with $k>1$ odd. The $d$ in \eqref{eq:Hg} are the
odd squarefree divisors of $k$ congruent to $1$ modulo $4$.
Consequently $u_p^k=1$ for every $p\in E_g$. In $\mu_k$ the least
real part is $-\cos(2\pi/g)$, attained at exactly two conjugate
roots. At every other prime dividing $g$ choose $u_p=-1$. These
choices are compatible, since each admissible $d$ contains an
even number of primes congruent to $3$ modulo $4$. Thus all
coordinatewise minima occur simultaneously and there are precisely
$2^{|E_g|}$ choices. Multiplication gives \eqref{eq:C}.
\end{proof}

In $\Pp$ and $\Tt$ with $g=8$ one has $U_2^4=1$ almost surely, whereas for $g=42$
one has $U_3^{21}U_7^{21}=1$. The latter relation illustrates why
the joint law at $p\mid g$ is needed even when the marginal laws
at individual primes appear unrestricted.

\subsection{Comparison at a saddle point}
Fix $a\in\R\setminus\{0\}$ and $b\in\R$. Put
\[
 S_\chi=aY_\chi+b,\qquad S=aY+b,\qquad
 K_S(r)=\log\E\e^{rS},\qquad r\ge0 .
\]
We generally write $K(r)=K_S(r)$ when working with a single random
variable. The number field $K$ will always appear without an argument.
Define
\begin{equation}\label{eq:saddle}
 u=K'(r),\qquad v^2=K''(r),\qquad I=ru-K(r),\qquad
 P=r^{1/\sigma}.
\end{equation}
The function $K'$ is strictly increasing and unbounded, by
Lemma~\ref{lem:variance} below.

\begin{theorem}\label{thm:compare}
In every row of Table~\ref{tab:range} we have
\begin{equation}\label{eq:cdf}
 \sup_{x\in\R}\left|\PX(Y_\chi\le x)-\Prob(Y\le x)\right|
 \ll R^{-\sigma}.
\end{equation}
For fixed $a,b$ and $r\to\infty$ with $r\le c R^\sigma$ we have
\begin{align}
 \PX(S_\chi>u)&=\Prob(S>u)\big(1+O(r/R^\sigma)\big),
                                      \label{eq:transfer}\\
 \Prob(S>u)&=\frac{\e^{-I}}{rv\sqrt{2\pi}}
       \left(1+O\left(\frac1{rv}\right)\right),\qquad
 rv\asymp\sqrt{\frac{P}{\log P}}.       \label{eq:saddletail}
\end{align}
The constants here may also depend on $a,b$. For a sufficiently
small $c$ the quotient in \eqref{eq:transfer} lies between $1/2$
and $2$ throughout the indicated range for large $r$.
\end{theorem}

\begin{remark}\label{rem:upto}
The results for Table~\ref{tab:range} also hold for $1<q_\chi\le X$, after adjustment of the
range constants. Indeed, for dyadic intervals above $\sqrt X$ the
parameters $R$ are comparable to $R(X)$ and the model is the same.
One can sum whole intervals down to the first lower endpoint below
$\sqrt X$. The remaining proportion is $O(X^{-1/2}\log X)$ by
Lemma~\ref{lem:average}. By \eqref{eq:saddletail} and
Lemma~\ref{lem:variance}, the model probabilities are at least
$X^{-1/4}$ on decreasing $c$. The remaining proportion is then
negligible even for the relative comparison. The same summation
works for Theorem~\ref{thm:primerates}, since the main terms in the
negative logarithms are common to the intervals and are $o(\log X)$.
For Theorem~\ref{thm:primepaired}, the ratio over the retained
intervals is a weighted mean of their ratios, all of which lie
between the same two bounds.
\end{remark}

\section{Arithmetic estimates}\label{sec:arithmetic}
Our main arithmetic input is an estimate for $\EX\chi(n)$ that
remains uniform when $n$ has many small prime factors. Write
$D=R/\log R$ and let $P^+(n)$ denote the largest prime divisor of
$n$, with $P^+(1)=1$.

\begin{lemma}\label{lem:average}
For $\Pp$ the cardinality is asymptotic to $X/\log X$. For $\Tt$
it is asymptotic to a positive constant times $X$. For $\Ff$
it is asymptotic to $a_g XN^{k_g-1}$, where $a_g>0$ and
$k_g=\#\{d>1:d\mid g\}$. In each row of Table~\ref{tab:range}, for any fixed
$B>0$ there are $\eta,\delta>0$ such that
\begin{equation}\label{eq:monomial}
 \EX\chi(n)=\E U(n)+O(\e^{-\delta D})
 \quad\text{if}\quad P^+(n)\le N^B,\quad \log n\le\eta R .
\end{equation}
\end{lemma}

\subsection{Kummer characters}\label{sec:kummer}
For $n\ge1$, let $\xi_n$ be the primitive finite order Hecke
character of $K=\Q(\zeta_g)$ attached to the character
\[
 \operatorname{Gal}(K(n^{1/g})/K)\longrightarrow\mu_g,\qquad
 \rho\longmapsto \rho(n^{1/g})/n^{1/g}.
\]
By abelian reciprocity its value at a prime ideal $\pp\nmid gn$
is the $g$th power residue symbol $(n/\pp)_g$. In particular
\begin{equation}\label{eq:conductor}
 \N\mathfrak f_{\xi_n}\ll_g (2n)^{O_g(1)},\qquad
 \xi_n=1\ \Longleftrightarrow\ n\in K^{\times g}.
\end{equation}
Indeed the minimal polynomial over $K$ of $n^{1/g}$ is a monic
factor of $T^g-n$ over the ring of integers. Its discriminant
divides that of $T^g-n$, up to a unit. The relative field
discriminant divides the discriminant of this factor. The
conductor--discriminant formula gives \eqref{eq:conductor}
(see \cite[Ch.~VII]{Neu}). This argument also bounds the absolute
discriminant of $K(n^{1/g})$ by $(2n)^{O_g(1)}$.

For $\Pp$, $\Tt$ and also $\Ff$ when $g$ is prime, the law in
Section~\ref{sec:models} gives
\begin{equation}\label{eq:orth}
 \E U(n)=\one_{n\in K^{\times g}}\prod_{p\mid n}(1-\delta_p)
\end{equation}
where $\delta_p=0$ at $p\mid g$ unless \eqref{eq:wild} applies.
To see this, suppose $n\in K^{\times g}$ and let $\alpha=n^{1/g}>0$.
Since $K$ contains $\mu_g$, we have $\alpha\in K$. Complex
conjugation is central in $\operatorname{Gal}(K/\Q)$, so every
conjugate of $\alpha$ is real. For odd $g$ it follows that
$\alpha\in\Q$. For even $g$ we have $\alpha^2\in\Q$, whence
\[
 n=a^g d^{g/2},\qquad a\in\Q_{>0},\quad d\ge1\ \text{squarefree},
 \qquad d=1\ \text{or}\ \Delta_d\mid g .
\]
Here we used the conductor criterion for quadratic subfields of a
cyclotomic field. The converse holds by the same criterion.
Modulo $g$ the exponent vectors of these integers form precisely the
subgroup generated by the relations in \eqref{eq:Hg}, extended by
zero at primes outside $g$. Finite character orthogonality on $H_g$
now proves \eqref{eq:orth}. When $g$ is prime there are no nontrivial
relations, including for $g=2$.

\subsection{Prime conductors}
If $q\nmid g$ is a rational prime, a prime above $q$ in $K$ has
residue degree one exactly when $q\equiv1\bmod g$. In that case
the maps
\[
 \chi_{\oo}(a)=(a/\oo)_g,\qquad \oo\mid q,
\]
give all the $\varphi(g)$ characters modulo $q$ of exact order $g$,
each once. In fact the reduction of $\chi_{\oo}(a)$ modulo $\oo$
is $a^{(q-1)/g}$ for $(a,q)=1$, and the conjugates are its powers
with exponent prime to $g$. This gives the asserted cardinality
by the prime number theorem in arithmetic progressions. It also
shows that all arithmetic vectors at $p\mid g$ satisfy
\eqref{eq:Hg} once $X>g$.

For $P^+(n)\le N^B$ and large $X$, no prime in the interval divides
$gn$. Thus the sum over $\Pp(X)$ equals
\[
 \sum_{X<\N\oo\le2X}\xi_n(\oo)+O_g(\sqrt X),
\]
where $\oo$ runs over prime ideals and the error removes residue
degrees greater than one. If $\xi_n$ is principal every summand in
the original average is $1$. Otherwise GRH gives
\[
 \sum_{X<\N\oo\le2X}\xi_n(\oo)
 \ll_g \sqrt X\,\log(2Xn).
\]
Indeed, apply the second inequality of \cite[Corollary~1.2]{GM}
to $L=K(n^{1/g})$ over $K$ at $X$ and $2X$. All prime ideals
in this interval are unramified, since the rational primes
dividing $gn$ are at most $N^B$ for large $X$ and the residue
degrees are bounded. Summation against the nontrivial character
of $\operatorname{Gal}(L/K)$ cancels the main terms.
Here $[L:\Q]\ll_g1$ and $\log|\Delta_L|\ll_g\log(2n)$ by the
discriminant bound in Section~\ref{sec:kummer}. The required
GRH for $\zeta_L$ follows from its factorization into the Hecke
$L$-functions in our hypothesis.

Without GRH we use \eqref{eq:perturbed}, proved independently
in Section~\ref{sec:primeeven}. For odd $g$ every nonprincipal
$\xi_n$ is nonreal, so the correction there is zero and the
exponent $\sqrt{N/\log N}$ is comparable to $D$.
For even $g$ and $\log n\le\eta\log N$, \eqref{eq:conductor}
gives $\N\mathfrak f_{\xi_n}\ll_g N^{O_g(\eta)}$. The proof of
\eqref{eq:excsize} shows that the exceptional character, if present,
has conductor norm $\gg_g N^{c_g}$ for some $c_g>0$. Taking
$\eta$ small excludes it. The remaining error in
\eqref{eq:perturbed} suffices for \eqref{eq:monomial}.

\subsection{A Dirichlet series in the conductor}
We next consider $\Tt$, or $\Ff$ for prime $g$. Sum over all
conductors allowed by the family, temporarily including the trivial
character of conductor one. For $\re s>1$ let
\[
 F_n(s)=\sum_{\chi}\chi(n)q_\chi^{-s}.
\]
The condition at each prime is independent in this series.
At $p\nmid gn$ the local factor is $1$ unless $p\equiv1\bmod g$,
in which case it is
\[
 1+p^{-s}\sum_{\pp\mid p}\xi_n(\pp).
\]
Indeed, a nontrivial allowed local character has conductor $p$ and
exact order $g$ since $p\nmid g$. The coefficient of $p^{-s}$
agrees in both cases with that of $L_K(s,\xi_n)$.
At $p\mid n$ the local factor of $F_n$ is $1$.

In $\Tt$ the local factor at $p\mid g$ is $1$ as well. In
$\mathcal F_\ell$ for odd prime $\ell$, a nontrivial local
character at $\ell$ of order $\ell$ has conductor $\ell^2$,
and there are $\ell-1$ such characters. For $\ell=2$ there is
one primitive quadratic local character of conductor $4$ and there
are two of conductor $8$. These assertions follow from the
structure of $(\Z/\ell^j\Z)^\times$. The respective factors of
$F_1(s)$ at $\ell$ are
\[
 1+(\ell-1)\ell^{-2s}\quad\text{and}\quad
 1+4^{-s}+2\cdot8^{-s}.
\]
Taking their reciprocals at $s=1$ gives the nonvanishing
probabilities in \eqref{eq:wild}. For odd prime order $\ell$ and
$p\equiv1\bmod\ell$, the local nonvanishing probability
$p/(p+\ell-1)$ already occurs in \cite[(2.2)]{DDLL} for conductors
coprime to $\ell$.

We obtain
\begin{equation}\label{eq:Dir}
 F_n(s)=L_K(s,\xi_n)H_n(s),\qquad
 |H_n(s)|\ll_g \exp\!\big(O_g((\log(2n))^{1/4})\big)
 \quad(\re s\ge3/4).
\end{equation}
In fact the local factors of $H_n$ are $1+O_g(p^{-2\re s})$
away from $gn$, so the product converges absolutely for $\re s>1/2$.
At $p\mid n$ the inverse Hecke factor costs at most
$(1+p^{-3/4})^{[K:\Q]}$. Splitting the sum of $p^{-3/4}$ for
$p\mid n$ at $\log(2n)$ gives the displayed bound.

The pole at $s=1$ occurs only if $n\in K^{\times g}$. In this case
every allowed local character away from $n$ has value $1$ on $n$.
For $p\nmid g$ this follows from the power residue symbol. For
the additional local factors in $\mathcal F_\ell$ it follows since
$n$ is a rational $\ell$th power. Removing the factors at $p\mid n$
and using \eqref{eq:orth} gives
\begin{equation}\label{eq:res}
 \underset{s=1}{\operatorname{Res}}\, F_n(s)
  =c_{\mathcal A}\E U(n),\qquad
 c_{\mathcal A}=\underset{s=1}{\operatorname{Res}}\, F_1(s)>0,
\end{equation}
where $\mathcal A$ denotes the family. Positivity follows from the
nonzero positive local factors of $H_1(1)$.

\subsection{Uniformity in the integer being averaged}\label{sec:smoothing}
Let $w$ be a smooth approximation to $\one_{(1,2]}$, supported
in $[1-X^{-\nu},2+X^{-\nu}]$, equal to $1$ on
$[1+X^{-\nu},2-X^{-\nu}]$, with $0\le w\le1$ and derivatives
$w^{(j)}\ll_j X^{j\nu}$. Here $\nu>0$ is a small constant.
The number of allowed characters at a given conductor $q$ is
$O_{g,\eps}(q^\eps)$ by the local description. Hence smoothing
costs $O_{g,\eps}(X^{1-\nu+\eps})$ in the sum. For $3/4\le\re s\le2$
the Mellin transform satisfies
\[
 |\widehat w(s)|\ll_j (1+|\im s|)^{-1}
                  (1+|\im s|X^{-\nu})^{-j}
\]
by integration by parts, using that the derivatives are supported
on the two transition intervals. Mellin inversion and
\eqref{eq:res} give
\[
 \sum_\chi \chi(n)w(q_\chi/X)
 = c_{\mathcal A}X\widehat w(1)\E U(n)
   +\frac1{2\pi i}\int_{(3/4)}F_n(s)X^s\widehat w(s)\dd s .
\]
Here and below $\int_{(a)}$ denotes the integral up the vertical
line of real part $a$. By convexity, \eqref{eq:conductor} and
\eqref{eq:Dir}, the integral is
$O_g(X^{3/4+C_g'\nu}(2n)^{C_g'})$ for a constant $C_g'>0$.
Choose $\nu$ and then $\eta$ sufficiently small. This saves a
fixed power of $X$ for $\log n\le\eta N$. Taking $n=1$ gives the
cardinality assertion since $\widehat w(1)=1+O(X^{-\nu})$.

For the longer range $\log n\le\eta N\log N$ we need a bound
uniform over the entire vertical line. Suppose $\xi_n$ is
nonprincipal and GRH holds, and put $Q=\N\mathfrak f_{\xi_n}$.
On $\re s=5/8$ the analytic logarithm obtained from the Euler
product satisfies
\[
 |\log L_K(s,\xi_n)|\ll_g \log(3Q(3+|\im s|)).
\]
This follows by Borel--Carath\'eodory on discs centered at
$2+i\im s$ with radii $11/8$ and $23/16$, using the polynomial
growth bound on the larger disc. The same estimate holds in the
strip up to $9/8$, where absolute convergence gives $O_g(1)$.
Apply the three-lines theorem to
$\log L_K(s,\xi_n)\exp((s-3/4-it)^2)$ in this strip. We obtain,
for \emph{every} real $t$,
\begin{align*}
 \log|L_K(3/4+it,\xi_n)|&\ll_g
      \big(\log(3Q(3+|t|))\big)^{3/4},\\
 |L_K(3/4+it,\xi_n)|&\ll_{g,\eps}
   \exp\!\big(O_g((\log(3Q))^{3/4})\big)(3+|t|)^\eps .
\end{align*}
The exponential factor is $X^{o(1)}$ by \eqref{eq:conductor}.
The bound for $H_n$ is also $X^{o(1)}$. Thus the integral on the
new line is $O(X^{3/4+\nu\eps+o(1)})$. For principal $\xi_n$
the fixed function $\zeta_K(s)$ satisfies a polynomial bound on
this line, which is sufficient on choosing $\nu$ small. Removing
the smoothing and dividing by the cardinality proves
Lemma~\ref{lem:average} for $\Tt$ and for $\Ff$ of prime order.

\subsection{All primitive characters of composite order}\label{sec:all}
We complete the proof of Lemma~\ref{lem:average}. Let $g$ be
composite. For $h\mid g$ put
\[
 F_{h,n}(s)=\sum_{\substack{\chi\ {\rm primitive}\\\ord\chi\mid h}}
                  \chi(n)q_\chi^{-s},\qquad
 F_n^{=g}(s)=\sum_{h\mid g}\mu(g/h)F_{h,n}(s).
\]
The sums include the trivial character, and M\"obius inversion
selects exact order $g$ in the second series. Put $K_d=\Q(\zeta_d)$
and write $\xi_{d,n}$ for the Kummer character of
Section~\ref{sec:kummer} with $g$ replaced by $d$. We have
\[
 F_{h,n}(s)=H_{h,n}(s)\prod_{\substack{d\mid h\\d>1}}
                             L_{K_d}(s,\xi_{d,n}).
\]
In fact, at $p\nmid gn$ the coefficient of $p^{-s}$ on the left
is the sum of the values at $n$ of the nontrivial characters modulo
$p$ of order dividing $h$. Grouping by exact order $d$ identifies
this coefficient with the sum over degree-one primes of the $K_d$
on the right. At $p\mid n$ the left factor is one, and at
$\ell\mid g$ it is a finite sum over primitive local characters of
order dividing $h$. Thus $H_{h,n}$ is holomorphic for $\re s>1/2$
and satisfies the bound in \eqref{eq:Dir} on $\re s\ge3/4$.

The pole at one has order at most $k_h$. Since $k_h<k_g$ for
$h<g$, the coefficient of $(s-1)^{-k_g}$ can be nonzero only if
\[
 n\in \bigcap_{d\mid g,\ d>1}K_d^{\times d}.
\]
For odd $g$ this means that $n$ is a rational $g$th power.
For even $g$, write $n=a^g b^{g/2}$ as in
Section~\ref{sec:kummer}, with $b$ squarefree. The conditions for
$d\mid g/2$ hold automatically. For every other $d\mid g$ the
integer $g/d$ is odd, so for $b>1$ the condition is $\Delta_b\mid d$.
The greatest common divisor of these $d$ is $2^{v_2(g)}$.
Hence $b=1$, with the sole additional possibility $b=2$ if
$8\mid g$. Thus the intersection condition is
\[
 g\mid v_p(n)\quad\text{for every }p,
 \qquad\text{with $g$ replaced by $g/2$ at $p=2$ if $8\mid g$.}
\]

Let $A_g$ be the coefficient of $(s-1)^{-k_g}$ for $n=1$.
It is positive by the residues of the Dedekind zeta functions
and the positive convergent product $H_{g,1}(1)$. Under the
intersection condition all the Hecke factors for $h=g$ are
principal. We claim that the corresponding coefficient for $n$
is
\[
 A_g\prod_{p\mid n}(1-\delta_p).
\]
At $p\mid n$ the local factor of $F_{g,n}$ is one, whereas that
of $F_{g,1}$ at $s=1$ is given by \eqref{eq:fullmass}. At $p\nmid n$
every local character of order dividing $g$ takes the value one
at $n$ if $n$ is a $g$th power.

It remains to check the extra case $8\mid g$ and $n=2^{g/2}a^g$.
For $p\nmid n$ we have $p$ odd. If $\ord\eta_p\mid g/2$ then
$\eta_p(2)^{g/2}=1$. Otherwise $2^{v_2(g)}\mid\ord\eta_p$, so
$p\equiv1\bmod8$. Now $2$ is a square modulo every power of $p$,
again giving $\eta_p(2)^{g/2}=1$. Thus all factors at $p\nmid n$
are unchanged, proving the claim. Including the intersection
condition gives exactly $A_g\E U(n)$ for the independent variables
in Section~\ref{sec:models}. In particular no joint constraint
between distinct primes dividing $g$ survives in the limiting law.

Uniformly for $\log n\ll\log N\log_2 N$, all other coefficients
of the principal part at one are $N^{o(1)}$. To see this, remove
the poles of the fixed zeta functions. On
$|s-1|\le c/\log(3n)$ each nonprincipal factor is
$\ll_g(\log(3n))^{O_g(1)}$. Indeed interpolate between the polynomial
bound on $\re s=3/4$ and absolute convergence on
$\re s=1+1/\log(3n)$ by three lines with the factor $\exp((s-1)^2)$.
The exponent of the polynomial in $n$ is $O(1/\log(3n))$ on the
disc. Now use the bound on $H_{h,n}$ and Cauchy's estimates for
the finitely many derivatives required.

In the shift of Section~\ref{sec:smoothing} the integral on the
new line and the smoothing errors are $O(X^{1-c})$ for some
$c>0$, since $n=X^{o(1)}$. Taking the residue gives
\[
 \sum_{\chi\in\Ff(X)}\chi(n)=
   \frac{A_g}{(k_g-1)!}XN^{k_g-1}\E U(n)
           +O\big(XN^{k_g-2+o(1)}\big).
\]
Taking $n=1$ and dividing proves the lemma with
$a_g=A_g/(k_g-1)!$ and error $N^{-1+o(1)}$, since
$R/\log R\sim\log N$ in this case.

We shall also use a stronger estimate in the absence of poles.
In the same range of $n$, if some prime $p\nmid g$ has $v_p(n)=1$,
then for some $c>0$
\begin{equation}\label{eq:singleprime}
 \EX\chi(n)\ll X^{-c}.
\end{equation}
Indeed $p$ is unramified in every $K_d$ with $d\mid g$. Its
valuation rules out a $d$th power for every $d>1$, so that the
contour shift encounters no pole, even for the proper divisors
of $g$.

\subsection{Approximation outside an exceptional set}
\begin{lemma}\label{lem:short}
In each row of Table~\ref{tab:range} one can fix $B$ sufficiently
large and take $y=\lfloor N^B\rfloor+1/2$ so that, except for a
proportion $O(X^{-\delta_0})$ of the characters, one has
\begin{equation}\label{eq:short}
 Y_\chi=\sum_{p\le y}-\log|1-\chi(p)p^{-\sigma}|+O(N^{-40}).
\end{equation}
Here $\delta_0>0$ is fixed. If GRH is assumed for the Dirichlet
$L$-functions in the family, there are no exceptions.
\end{lemma}

\begin{proof}
If Dirichlet GRH is assumed, take $1/2<\alpha<\sigma$. Otherwise
we have $\sigma>\sigma_g$ and choose $\sigma_g<\alpha<\sigma$.
In the latter case put $T=4y^3\le N^{3B+1}$ and let
$N(\alpha,T,\chi)$ count, with multiplicity, the zeros of
$L(s,\chi)$ in $\re s\ge\alpha$, $|\im s|\le T$. Writing $\mathcal C$
for the chosen family, we have for any $\eps>0$
\[
 \sum_{\chi\in\mathcal C}N(\alpha,T,\chi)
 \ll_{g,\alpha,B,\eps} X^{\theta_g(\alpha)+\eps},\qquad
 \theta_g(\alpha)=
 \begin{cases}
  4(1-\alpha)/(3-2\alpha)&g=2,\\
  1-(\alpha-\sigma_g)/2&g=3,4,6,\\
  135(1-\alpha)/32&\text{otherwise},
 \end{cases}
\]
where $\sigma_4$ is the threshold for $\mathcal C$.

For $g=2$ use the first term of Corrigan's estimate
\cite[Theorem~1.3, (1.8)]{CorMS}. For $g=3,4,6$ apply
Lemma~\ref{lem:qzeros} at height $N^{3B+1}$. In particular, for
$g=3,6$ the second term of \cite[Theorem~2.2]{Cor} gives the
exponent $4(1-\alpha)$ at logarithmic heights, with a power
saving for $\alpha>3/4$. Lemma~\ref{lem:qzeros} gives a saving
throughout $\alpha>7/10$. In the remaining cases
Lemma~\ref{lem:density} at height $N^{3B+1}$ allows
$\alpha>103/135$ in place of $129/167$ in \cite[Theorem~3]{HB}.

Since $\theta_g(\alpha)<1$, choosing $\eps$ sufficiently small
gives $O(X^{1-\delta})$ exceptions for some $\delta>0$.
Every family has size $\gg X/\log X$ by Lemma~\ref{lem:average}.
Thus the exceptional proportion is $O(X^{-\delta_0})$ for any
fixed $0<\delta_0<\delta$. This includes the rows with $R=N\log N$
when only the stated Hecke hypothesis is used. Under Dirichlet GRH
the exceptional set is empty, and we may take any fixed $\delta_0>0$.

For the remaining characters continue $\log L$ from the right.
With $b_0=(\sigma-\alpha)/2$, Borel--Carath\'eodory gives
$\log L(\sigma+w,\chi)\ll_{\sigma,\alpha}N$ on
$-b_0\le\re w\le1$, $|\im w|\le y^3$, by the disc argument above
with radii adjusted to the margin $b_0$. Apply truncated Perron
inversion to $\log L(\sigma+w,\chi)y^w/w$ on $\re w=1$ up to
height $y^3$. The coefficients of $\log L$ have modulus at most
one. The truncation error is $O(y^{-1}\log y)$ by separating
$y/2<n<2y$ and using $|n-y|\ge1/2$. Moving to $-b_0$ crosses just
the pole at $0$ and costs $O(N(y^{-b_0}\log y+y^{-2}))$.
Finally
\[
 \sum_{\substack{p\le y,\ j\ge2\\p^j>y}}\frac1{j p^{j\sigma}}
 \ll_\sigma y^{1/2-\sigma}.
\]
For $p\le\sqrt y$ use a geometric series starting at the first
omitted power, and for $p>\sqrt y$ sum $O(p^{-2\sigma})$.
Choosing $B$ large and taking real parts proves \eqref{eq:short}.
\end{proof}

\subsection{A bias in the full quartic family}\label{sec:bias}
The error $N^{-1+o(1)}$ in Section~\ref{sec:all} cannot be
reduced to $o(1/N)$ for a fixed model. The average of $\chi(4)$
already detects the obstruction. For $j=4,8$ write
\[
 P_j(s)=\prod_{p\equiv1\bmod j}
          \left(1-\frac4{(p^s+1)^2}\right),\qquad P_j=P_j(1).
\]
These products converge absolutely for $\re s>1/2$.

\begin{proposition}\label{prop:fullquartic}
Let $\mathcal F_4^{\mathrm{odd}}(X)$ denote the characters in
$\mathcal F_4(X)$ of odd conductor. Put
\[
 \kappa_{\rm ar}=\frac{4\pi}{7P_4}
      \left(1-\frac{2\log(1+\sqrt2)}{\pi}P_8\right)>0 .
\]
There are absolute constants $\delta>0$ and $d,d_{\rm odd}\in\R$
such that, unconditionally,
\begin{align*}
 \frac{1}{|\mathcal F_4(X)|}
  \sum_{\chi\in\mathcal F_4(X)}\chi(4)
   &=-\frac{\kappa_{\rm ar}}{\log X+d}
          +O\left(\frac{X^{-\delta}}{\log X}\right),\\
 \frac{1}{|\mathcal F_4^{\mathrm{odd}}(X)|}
  \sum_{\chi\in\mathcal F_4^{\mathrm{odd}}(X)}\chi(4)
   &=-\frac{7\kappa_{\rm ar}}{4(\log X+d_{\rm odd})}
          +O\left(\frac{X^{-\delta}}{\log X}\right).
\end{align*}
The two shifts satisfy
\[
 d_{\rm odd}-d=\frac{9\log 2-\pi/P_4}{7}>0 .
\]
\end{proposition}

\begin{proof}
We first compute the common numerator. For $\re s>1$ put
\[
 A(s)=\sum_{\ord\chi\mid4}\frac{\chi(4)}{q_\chi^s},\qquad
 B(s)=\sum_{\ord\chi\mid2}\frac{\chi(4)}{q_\chi^s},
\]
where both sums run over primitive characters of all conductors
and include the character of conductor one. Their difference selects
exact order four. The weight $\chi(4)$ vanishes at even conductors.
At an odd prime $p$ the nontrivial quadratic character takes the
value $1$ at $4$. If $p\equiv1\bmod4$, each of the two quartic
characters takes the value $a_p=(2/p)$, the Legendre symbol.
Consequently
\[
 B(s)=\frac{\zeta(s)}{\zeta(2s)(1+2^{-s})},\qquad
 \frac{A(s)}{B(s)}=\prod_{p\equiv1\bmod4}
           \left(1+\frac{2a_p}{p^s+1}\right).
\]

Let $\chi_d$ denote the primitive quadratic character of fundamental
discriminant $d$. Comparing the four odd residue classes modulo $8$
gives
\[
 \frac{A(s)}{B(s)}
 =\frac{L(s,\chi_8)L(s,\chi_{-8})}{\zeta(2s)(1-2^{-2s})}\,P_8(s).
\]
Indeed, at $p\equiv1\bmod8$ the remaining factor with $x=p^{-s}$
is $(1+3x)(1-x)/(1+x)^2=1-4x^2/(1+x)^2$. At $p\equiv5\bmod8$
the local quotient $(1-x)/(1+x)$ is already accounted for by the
two $L$-functions and the zeta factor. At the other odd primes
the quotient is one. Integrating the two generating functions gives
\[
 L(1,\chi_8)=\int_0^1\frac{1-t^2}{1+t^4}\dd t
 =\frac{\log(1+\sqrt2)}{\sqrt2},\qquad
 L(1,\chi_{-8})=\int_0^1\frac{1+t^2}{1+t^4}\dd t
 =\frac{\pi}{2\sqrt2}.
\]
Thus the residue of $A-B$ at one is $-b(1-\rho)$, where
\[
 b=\underset{s=1}{\operatorname{Res}}\,B(s)=\frac4{\pi^2},
 \qquad \rho=\lim_{s\to1}\frac{A(s)}{B(s)}
       =\frac{2\log(1+\sqrt2)}{\pi}P_8\in(0,1).
\]

We next count the characters without the weight. Write
$D_j(s)=\sum_{\ord\chi\mid j}q_\chi^{-s}$ for $j=2,4$ and use
the superscript $\mathrm{odd}$ for the restriction to odd conductors.
Comparing the factors at the odd primes gives
\[
 D_2^{\rm odd}=B,\qquad
 D_4^{\rm odd}(s)= B(s)^2L(s,\chi_{-4})P_4(s).
\]
In fact the latter product has factor $1+3p^{-s}$ at
$p\equiv1\bmod4$ and $1+p^{-s}$ at $p\equiv3\bmod4$.
At $2$, the factors of
$D_2$ and $D_4$ respectively are
\[
 W_2(s)=1+4^{-s}+2\cdot8^{-s},\qquad
 W_4(s)=W_2(s)+4\cdot16^{-s}.
\]
Indeed, a character of $2$-power conductor and order dividing
four factors through modulus $16$, and precisely four such
characters have exact order four. Thus $D_j=W_jD_j^{\rm odd}$. Write
\[
 D_4(s)-D_2(s)=\frac{a}{(s-1)^2}+\frac{a_1}{s-1}+O(1),\qquad
 a=W_4(1)b^2L(1,\chi_{-4})P_4=\frac{7P_4}{\pi^3}.
\]
The double pole for $D_4^{\rm odd}-B$ has leading coefficient
$a_{\rm odd}=4a/7$, since $W_4(1)=7/4$. Write $a_{1,{\rm odd}}$
for its residue.

Apply the smoothing and contour shift of Section~\ref{sec:smoothing}
to each series, using the Euler products over odd primes for the
odd family. The $L$-functions are fixed and the local counts give
coefficients $O_\eps(q^\eps)$. The integrals on the new line and
the removal of the smooth cutoff thus cost $O(X^{1-\delta})$ for
some $\delta>0$. At the double pole we use
\[
 \widehat w(1)=1+O(X^{-\nu}),\qquad
 \widehat w'(1)=\int_1^2\log t\dd t+O(X^{-\nu})
              =2\log2-1+O(X^{-\nu}).
\]
Put
\[
 d=2\log2-1+\frac{a_1}{a},\qquad
 d_{\rm odd}=2\log2-1+\frac{a_{1,{\rm odd}}}{a_{\rm odd}}.
\]
Taking residues and decreasing $\delta$ if necessary gives
\begin{align*}
 \sum_{\chi\in\mathcal F_4(X)}\chi(4)
    &=-b(1-\rho)X+O(X^{1-\delta}),\\
 |\mathcal F_4(X)|&=aX(\log X+d)+O(X^{1-\delta}),\\
 |\mathcal F_4^{\mathrm{odd}}(X)|
    &=\tfrac47 aX(\log X+d_{\rm odd})+O(X^{1-\delta}).
\end{align*}

To compare the shifts, write $C(X)$ and $C_o(X)$ for the two
cardinalities in the order above. Let $B_o(X)$ count odd squarefree
integers in $(X,2X]$. Then $B_o(X)=bX+O(\sqrt X)$ by M\"obius
inversion. The conductor at $2$ gives the exact identity
\[
 C(X)=C_o(X)+C_o(X/4)+2C_o(X/8)+4C_o(X/16)+4B_o(X/16).
\]
The last term occurs because a character of conductor $16$ already
has order four, so the odd part may have order dividing two.
Comparing coefficients of $X$ gives
\[
 d_{\rm odd}-d=\frac97\log2-\frac{b}{4a}
              =\frac{9\log2-\pi/P_4}{7}.
\]
This is positive since
$P_4\ge1-\sum_{k\ge1}(2k+1)^{-2}=2-\pi^2/8$.
Dividing the common numerator by the two counts and using
$b(1-\rho)/a=\kappa_{\rm ar}$ proves the proposition.
\end{proof}

Thus the ratio of the odd-conductor mean to the full mean is
\[
 \frac74\left(1-\frac{d_{\rm odd}-d}{\log X}
                   +O\left(\frac1{(\log X)^2}\right)\right).
\]
On replacing $(X,2X]$ by $1<q_\chi\le X$, both shifts decrease
by $2\log2$, as follows by summing the dyadic counts.

There is also a restriction on the scale of \eqref{eq:monomial}.
For either family any fixed model with a vanishing error must
satisfy $\E U(4)=0$. Applying \eqref{eq:monomial} at $n=4$ alone,
with decay constant $\delta_1>0$ and $R\to\infty$, gives
\[
 N^{-1}\ll\exp(-\delta_1 R/\log R),\qquad
 R\ll_{\delta_1}\log N\log_2 N.
\]
The full quartic row of Table~\ref{tab:range} therefore attains
the largest possible order of $R$ for this fixed-model estimate.
This argument places no such restriction on a direct comparison of
the two distribution functions.

\section{Complex moments on a common set}\label{sec:moments}
We adapt the weighted truncation of Dong and Wang \cite{DW},
developed for quadratic characters in the strip by Dong, Feng and
Wang \cite[Sections 14--16]{DFW}. Here the local expansions must
respect the joint law at the primes dividing $g$. We also need to
control the weight of the characters excluded by Lemma~\ref{lem:short}.

For $S_\chi$ and $S$ as in Theorem~\ref{thm:compare}, the following
proposition allows the same exceptional set to be used at every
point of a complex disc. When $S_\chi$ may be infinite, the
restricted mean below denotes a sum over the indicated set divided
by the size of the whole family.

\begin{proposition}\label{prop:mom}
There are constants $c_0,c_1>0$ and a subset $\mathcal G$ of
the family with $\PX(\mathcal G^c)\ll\exp(-c_1 R/\log R)$ such that
for $s=r+it$, $r\ge0$, $|s|\le c_0R^\sigma$,
\begin{equation}\label{eq:mom}
 \EX[\one_{\mathcal G}\e^{sS_\chi}]
 =\E\e^{sS}+O(R^{-20}\e^{K(r)}).
\end{equation}
\end{proposition}

\subsection{Local expansions}
Fix the constant $B$ of Lemma~\ref{lem:short}, enlarging it if
necessary. Use Lemma~\ref{lem:average} with $B+1$ in place of $B$.
Put
\[
 z=\lambda R,\qquad M=\frac{z}{\log z},\qquad W=z^\sigma
\]
for a small fixed $\lambda>0$. In particular $M\ll\lambda D$ for
large $X$. To use the same expressions on both probability spaces,
write $u_p$ for either $U_p$ or $\chi(p)$, and put
$L_p(u)=-a\log|1-u p^{-\sigma}|$. Decompose the truncated sum as
\[
 S_y=S_0+\sum_{j\ge0}S_j^*,\qquad
 S_0=b+\sum_{p\le z}L_p(u_p),\qquad
 S_j^*=\sum_{2^j z<p\le\min(2^{j+1}z,y)}L_p(u_p).
\]
We use only the $O(\log N)$ nonempty blocks.

On $\{0\}\cup\mu_g$ expand a local function in the basis
$1,u,\ldots,u^g$. This is ordinary Fourier expansion on $\mu_g$
after subtraction of the value at zero, with $u^g$ representing
the constant on $\mu_g$ extended by zero. The sum of the absolute
values of the coefficients is at most $(2g+1)$ times the supremum
norm. If zero is absent, use the ordinary expansion on $\mu_g$.
Indeed, $y<X$ ensures nonvanishing at every prime under consideration
in the prime conductor family. In the other families a prime can
divide an allowed conductor only if its local law assigns positive
mass to zero.
On the block at $p\mid g$ in $\Pp$ or $\Tt$ we use the Fourier
expansion on $H_g$. Its characters are restrictions of characters
of the ambient direct product. The arithmetic vectors indeed belong
to $H_g$ in both families, by multiplication of the vectors for prime
conductors. For $\Ff$ we expand at $p\mid g$ on the whole ambient
product of $\{0\}\cup\mu_g$, evaluating the result on the support.
For the normalized exponential below this causes no loss, since the
maximum and minimum on that product are both attained in the model.

Denote the sum of the absolute values in the resulting product
basis by $\norm{\cdot}$. This norm is submultiplicative since a
product of two basis elements is another basis element. In
particular $u^{g+1}=u$ on $\{0\}\cup\mu_g$. Conjugation preserves
the norm. Consider polynomials $F$ in the $S_j^*$ with arbitrary
coefficients depending on the variables at $p\le z$. Assign weight
$j+1$ to $S_j^*$. If each monomial has exponents $\nu_j$ with
$\sum_j(j+1)\nu_j\le4M$, each resulting basis element evaluates
to $\chi(n)$ or $U(n)$ for some $n$ with
\[
 \log n\le g\sum_{p\le z}\log p
   +g\sum_j\nu_j\big(\log z+(j+1)\log2\big)\ll_g z .
\]
Choose $\lambda$ small enough for this to be at most $\eta R$.
It follows that
\begin{equation}\label{eq:norm}
 \left|\EX F-\E F\right|\ll\e^{-\delta D}\norm F .
\end{equation}
The constants in the estimates $\norm F\le\exp(O(M))$ used below
are independent of $\lambda$ for all sufficiently large $X$.
We may therefore take $\lambda$ so small that the error in
\eqref{eq:norm} is at most $\e^{-10M}$ in all these applications.

For $s=r+it$ with $r\ge0$, normalize the small primes by
\[
 A_s=\frac{\e^{sS_0}}{\E\e^{rS_0}} .
\]
Then $|A_s|=A_r$, $\E A_r=1$, and
\begin{equation}\label{eq:norma}
 \norm{A_s}\le\exp(O_g(M)).
\end{equation}
To prove this, factor the denominator over the independent blocks.
The maximizing point of each real exponential at an ordinary prime
can be chosen to be a nonzero root. Its probability is bounded
below in terms of $g$. The fixed exceptional block also has all
its positive masses bounded below. Thus the normalized local
functions have bounded supremum and bounded coefficient norm.
There are $O(M)$ factors. This normalization is useful in particular
at $\sigma=1$, where bounding the entire small-prime exponential by
its largest value would be too costly.

\subsection{The exceptional set}
Write $\beta=\sigma-1/2>0$. The local expansions and the prime
number theorem give
\begin{align}
 \norm{W S_j^*}&\ll M\,2^{(1-\sigma)j},\label{eq:normblock}\\
 W|\E S_j^*|&\ll (M/W) 2^{-2\beta j},&
 W^2\sum_{p\ \mathrm{in\ block}\ j}p^{-2\sigma}
   &\ll M2^{-2\beta j}.\notag
\end{align}
The expectation bound uses $\E U_p=0$ for $p>z$. For real $t$,
Hoeffding's lemma gives
\begin{equation}\label{eq:hoeffding}
 \E\exp\{t W(S_j^*-\E S_j^*)\}
       \le\exp(Ct^2M2^{-2\beta j}).
\end{equation}
Integrating the resulting tail estimate and using $M/W\ll\sqrt M$
yields, for integers $l\ge1$,
\begin{equation}\label{eq:blockmom}
 (\E |W S_j^*|^{2l})^{1/(2l)}
       \ll\sqrt{lM}\,2^{-\beta j}.
\end{equation}

Fix $1<\rho<2^\beta$ and set
\[
 d_j=\frac{A M}{(j+1)^2\rho^{j+1}},\qquad
 \mathcal B=\bigcap_j\{|W S_j^*|\le d_j\}.
\]
First take $j+1\le M$ and $l=\lfloor M/(j+1)\rfloor$. The right side of
\eqref{eq:blockmom} divided by $d_j$ is
$\ll A^{-1}(j+1)^{3/2}(\rho 2^{-\beta})^j$. Choose $A$ large
so that this is $\le\e^{-c_2(j+1)}$ for some $c_2>0$.
Since $M/2\le l(j+1)\le M$, the resulting moment is exponentially
small in $M$ and has weighted degree at most $2M$. Apply \eqref{eq:norm}
to $(W S_j^*/d_j)^{2l}$, both alone and multiplied by $A_r$.
Indeed \eqref{eq:normblock} shows that its norm is at most
$\exp(O(l(j+1)))=\exp(O(M))$, and \eqref{eq:norma} gives the same bound
for the product. In the model the weighted moment equals the
unweighted one by independence. Also \eqref{eq:norm} applied to
$A_r$ gives $\EX A_r=1+O(\e^{-10M})$.

The remaining blocks $j+1>M$ are needed only when $R=\log N$
or $R=\log N\log_2 N$, since otherwise $\log N=o(M)$. We claim
that in these blocks, for $\mathcal E=\E$ or $\EX$,
\begin{equation}\label{eq:late}
 \mathcal E[(1+A_r)|W S_j^*|^2]\ll M2^{-2\beta j}.
\end{equation}
This follows in the model from \eqref{eq:blockmom} and independence.
For composite order in $\Ff$ we use
\[
 W S_j^*=aW\re\sum_{p\ \mathrm{in\ block}\ j}
       \frac{\chi(p)}{p^\sigma}
        +O\big((M/W)2^{-2\beta j}\big).
\]
The squared remainder is admissible since $M\ll W^2$. Bound the
square of the real part by the absolute square. The diagonal
contributes $\ll M2^{-2\beta j}$, using the bound on $\EX A_r$.
On expanding $1+A_r$, each off-diagonal term contains
$\chi(n_0 p q^{g-1})$ for distinct primes $p,q>z$ and an integer
$n_0$ supported on primes up to $z$. Each exponent in $n_0$ is
at most $g$. With $\eta$ as in Lemma~\ref{lem:average} for $B+1$,
\[
 \log(n_0pq^{g-1})\le g\sum_{\ell\le z,\ \ell\ {\rm prime}}\log\ell
    +g(B+1)\log N\le C_g'\lambda R+g(B+1)\log N\le\eta R
\]
on taking $\lambda<\eta/(2C_g')$ and $X$ large, since here
$R=\log N\log_2 N$. Also $P^+(n_0pq^{g-1})\le N^{B+1}$ and
$v_p(n_0pq^{g-1})=1$ with $p\nmid g$.
By \eqref{eq:singleprime} and \eqref{eq:norma} the total
off-diagonal contribution is
$\ll X^{-c}\exp(O(M))(Wy)^2$, which is negligible uniformly in $j$.

For $\Pp$ of even order apply \eqref{eq:perturbed} directly to
the expansion of $(1+A_r)|W S_j^*|^2$. All arguments have
logarithm $O_{g,B}(\log N)$ and the coefficient norm is
$\exp(O(M+j+1))=N^{O(1)}$ by \eqref{eq:norma} and
\eqref{eq:normblock}. The error $\exp(-c\sqrt{N/\log N})$
per term therefore suffices, and the corrected expectation of a
nonnegative function is at most twice its model expectation.
This proves \eqref{eq:late}.

Dividing \eqref{eq:late} by $d_j^2$ gives
$\ll M^{-1}(j+1)^4(\rho 2^{-\beta})^{2j}$, whose sum for $j+1>M$
is exponentially small in $M$. Markov's inequality and a union
bound give, for $\mathcal E=\E$ or $\EX$,
\begin{equation}\label{eq:bad}
 \mathcal E[(1+A_r)\one_{\mathcal B^c}]\ll\e^{-c_3M},\qquad
 \mathcal E A_r=1+O(\e^{-10M})
\end{equation}
for a fixed $c_3>0$.

\subsection{A polynomial of weighted degree}
Take $|s|\le c_4W$, where $c_4$ is small. Introduce an auxiliary
variable $w$ and define
\[
 F(w)=\exp\left(s\sum_j w^{j+1}S_j^*\right),\qquad
 \mathcal Q=\sum_{k\le M}[w^k]F(w).
\]
Thus the power of $S_j^*$ is charged degree $j+1$. On $\mathcal B$,
Cauchy's estimate on $|w|=\rho$ gives
\begin{equation}\label{eq:remainder}
 |F(1)-\mathcal Q|\ll_\rho
 \rho^{-M}\exp\left(c_4AM\sum_{j\ge0}(j+1)^{-2}\right)
 \ll\e^{-c_5 M}
\end{equation}
on taking $c_4$ sufficiently small. On the smaller circle $|w|=1/4$,
submultiplicativity and \eqref{eq:normblock} instead give
\[
 \norm{\mathcal Q}\ll4^M
 \exp\left(|s|\sum_j4^{-j-1}\norm{S_j^*}\right)
 \le\exp(O(M)).
\]
In particular \eqref{eq:norm} transfers the means of
$A_s\mathcal Q$ and $A_r|\mathcal Q|^2$.

For the latter mean, independence and \eqref{eq:hoeffding} yield
\begin{align}
 \E[A_r(|\mathcal Q|^2+|F(1)|^2)]
 &\le2\E\exp\left(2|s|\sum_j|S_j^*|\right)\notag\\
 &\le\exp\big(O(c_4^2 M)+o(M)\big).\label{eq:L2}
\end{align}
Here $|\mathcal Q|$ is bounded by the sum of the absolute values
of the full exponential series. For the second step put
$w_j=(1-2^{-\beta})2^{-\beta j}$, including empty blocks.
By convexity,
\[
 \E\exp\left(2|s|\sum_j|S_j^*|\right)
 \le \sum_{j\ge0}w_j\E\exp(2|s||S_j^*|/w_j).
\]
Using $\e^{|x|}\le\e^x+\e^{-x}$ and \eqref{eq:hoeffding} bounds
each expectation by $2\exp(O(c_4M/W+c_4^2M))$. This argument is
uniform even when the number of blocks exceeds $M$.

\begin{proof}[Proof of Proposition~\ref{prop:mom}]
On the arithmetic side let $\mathcal G$ be the intersection of
$\mathcal B$ with the set in Lemma~\ref{lem:short} on which
\eqref{eq:short} holds. By \eqref{eq:norma} the additional discarded
set has $A_r$-mass $\ll X^{-\delta_0}\exp(CM)$ with $C$ independent
of $\lambda$. Even at $R=N\log N$ we have $M\sim\lambda N$,
so $M\le 2\lambda N$ in every row for large $X$. Taking
$\lambda<\delta_0/(4C)$ bounds this mass by $O(X^{-\delta_0/2})$.
This choice also covers the case where only Hecke GRH is assumed. On the model side keep $\mathcal B$.
Cauchy--Schwarz with the weight $A_r$, \eqref{eq:bad} and
\eqref{eq:L2} bounds the contribution of the polynomial on the two
discarded sets by $O(\e^{-c_6M})$ after decreasing $c_4$ again.
The same holds for the exact exponential in the model.
Combining this with \eqref{eq:remainder} gives
\begin{align*}
 \EX[\one_{\mathcal G} A_s F(1)]
 &=\EX[A_s\mathcal Q]+O(\e^{-c_7M})\\
 &=\E[A_s\mathcal Q]+O(\e^{-c_7M})
  =\E[A_s F(1)]+O(\e^{-c_7M}).
\end{align*}
No bound on the arithmetic exponential outside $\mathcal G$ is
needed.

To restore the normalization, Jensen's inequality gives
\[
 \frac{\E\e^{rS}}{\E\e^{rS_0}}
 \ge\exp\left(-O\left(r\sum_{p>z}p^{-2\sigma}\right)\right)
 \ge \exp(-O(M/W)).
\]
For $p>y$ we have $|s|p^{-\sigma}=o(1)$ uniformly on our disc.
The local expansion and $\E U_p=0$ give
\[
 \prod_{p>y}\E\e^{sL_p(U_p)}
 =1+O\big((|s|+|s|^2)y^{1-2\sigma}\big)=1+O(N^{-30})
\]
on fixing $B$ sufficiently large. Applying this first with $s=r$
gives $\E\e^{rS_y}\ll\e^{K(r)}$. Hence
\[
 |\E\e^{sS_y}|\le\E\e^{rS_y},\qquad
 |\E\e^{sS}-\E\e^{sS_y}|\ll N^{-30}\e^{K(r)}.
\]
The estimate for the restricted mean above, with the normalization
restored, also gives $\EX[\one_{\mathcal G}\e^{rS_y}]\ll\e^{K(r)}$,
since $M/W=o(M)$.
Using this real estimate and \eqref{eq:short}, we can replace
$S_y$ by $S_\chi$ in the complex mean at a cost
$O(|s|N^{-40}\e^{K(r)})$. Since $M\asymp R/\log R$ and
$W=\lambda^\sigma R^\sigma$, all the errors after normalization
are $O(R^{-20})$, which proves the proposition.
\end{proof}

\section{The tilted distribution}\label{sec:tilt}
We require a quantitative local limit theorem since the correction
in \eqref{eq:ratio1} tends to zero. For the model write
\[
 \dd\Prob_r=\e^{rS-K(r)}\dd\Prob
\]
and use $\E_r$ for expectation with respect to this measure.
The blocks of Lemma~\ref{lem:extrema} remain independent.
Write $S=b+\sum_B S_B$, with $S_B=\sum_{p\in B}L_p(U_p)$.

\begin{lemma}\label{lem:variance}
As $r\to\infty$, the quantities in \eqref{eq:saddle} satisfy
\begin{equation}\label{eq:variance}
 K''(r)\asymp\frac{P}{r^2\log P},\qquad
 \sum_B \E_r|S_B-\E_rS_B|^3\ll\frac{P}{r^3\log P}.
\end{equation}
Consequently $|K'''(r)|\ll P/(r^3\log P)$, $K'(r)\to\infty$,
and $I\ll P/\log P$.
\end{lemma}

\begin{proof}
For an ordinary prime $p>P$ the $j$th centered absolute moment is
$O(p^{-j\sigma})$. For $p\le P$, the maximum of the local variable
has probability bounded below under the original measure. A value
at distance $d$ below the maximum contributes $O(d^j\e^{-rd})$
to the $j$th moment about this maximum, which is $O_j(r^{-j})$.
The same bound holds for the fixed block and, by the triangle
inequality, for moments about the tilted mean. Summation for $j=2,3$
gives both upper bounds. For $P<p\le2P$ two roots with distinct
real parts have tilted probabilities bounded below and their local
values differ by $\gg p^{-\sigma}$. This gives the lower variance
bound. Differentiation of the convergent local cumulant series
identifies $K'''$ with the sum of the third centered moments.
The last two assertions follow by integration since
$I'(r)=rK''(r)$ and $\int_2^\infty K''(r)\dd r$ diverges, including
when $\sigma=1$.
\end{proof}

\begin{lemma}\label{lem:local}
Under $\Prob_r$ the variable $S$ has a density bounded by $O(1/v)$
for $r\ge0$. If $p_r$ is the density of $(S-u)/v$, then as
$r\to\infty$,
\begin{equation}\label{eq:localclt}
 \sup_{x\in\R}\left|p_r(x)-\frac{\e^{-x^2/2}}{\sqrt{2\pi}}\right|
 \ll\frac1{rv}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\phi_r(t)=\E_r\e^{itS}$. Take
$Q=C\max(1,r,|t|)^{1/\sigma}$ with $C$ sufficiently large. For
$Q<p\le2Q$ all nonzero roots have tilted probabilities bounded
below, and $|t|$ times the diameter of the local support is at most
one. Applying $1-\cos x\gg x^2$ to the difference of two independent
copies of the local variable shows that
\[
 |\E_r\e^{it S_{\{p\}}}|^2\le1-c t^2 p^{-2\sigma}.
\]
Multiplication over this interval gives
\begin{equation}\label{eq:fourier}
 |\phi_r(t)|\le\exp(-c' t^2 Q^{1-2\sigma}/\log Q).
\end{equation}
In particular the bound is $\exp(-c'' t^2v^2)$ for $|t|\le r$
and large $r$, and $\exp(-c'' |t|^{1/\sigma}/\log |t|)$ for
$|t|\ge\max(r,3)$. Fourier inversion yields the first assertion,
using continuity and positivity of $K''$ on compact intervals.

For the rate in \eqref{eq:localclt}, put
$Z_B=(S_B-\E_r S_B)/v$ and $b_B^2=\E_r Z_B^2$. Taylor expansion at
zero, also applied to a centered Gaussian of variance $b_B^2$, gives
\[
 \left|\E_r\e^{iw Z_B}-\e^{-w^2 b_B^2/2}\right|
 \ll |w|^3\E_r|Z_B|^3 .
\]
Replace the factors of the characteristic function one at a time by
these Gaussian factors. For $|w|\le rv$, the product of all the
other factors is $O(\exp(-c w^2))$ at each step. Indeed the primes
in $(CP,2CP]$, even after deleting any one of them, supply a fixed
positive fraction of the total variance. Each such prime gives the
bound $\exp(-c w^2p^{-2\sigma}/v^2)$ for either choice of factor.
The replacement argument can first be made for finite products
containing this interval and then passed to the limit. We obtain
\[
 \left|\E_r\e^{iw(S-u)/v}-\e^{-w^2/2}\right|
 \ll |w|^3\e^{-cw^2}\sum_B\E_r|Z_B|^3
 \ll \frac{|w|^3\e^{-cw^2}}{rv},
\]
where the last inequality follows from \eqref{eq:variance}.
For $|w|>rv$ the integral of both characteristic functions in
absolute value is $o((rv)^{-1})$ by \eqref{eq:fourier} with $t=w/v$
and the Gaussian tail bound. Another application of Fourier
inversion proves \eqref{eq:localclt}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compare}]
The model tail equals
\[
 \Prob(S>u)=\frac{\e^{-I}}{rv}\int_0^\infty
               \e^{-w} p_r\!\left(\frac{w}{rv}\right)\dd w .
\]
Inserting \eqref{eq:localclt} and integrating the Gaussian error
at the origin proves \eqref{eq:saddletail}.

Let $T=c_0R^\sigma/2$ with $c_0$ from Proposition~\ref{prop:mom}.
For $0\le r\le T$ give each character in $\mathcal G$ probability
proportional to $\e^{rS_\chi}$ and the other characters probability
zero. Denote the resulting measure by $\Prob_{X,r}$. By
\eqref{eq:mom} the characteristic functions of $S_\chi$ under
$\Prob_{X,r}$ and $S$ under $\Prob_r$ differ by $O(R^{-20})$
for $|t|\le T$. In the arithmetic measure $|S_\chi|\ll y$ by
\eqref{eq:short}. In the model $\E_r|S|\le |K'(r)|+v\ll y$ by
Lemma~\ref{lem:variance} and the choice of $B$. As in
\cite[Section~16, (31)]{DFW}, split the integral in Esseen's
smoothing inequality \cite[Ch.~XVI]{Feller} at $|t|=y^{-2}$.
Using the first absolute moments below this cutoff and the density
bound of Lemma~\ref{lem:local}, we obtain
\begin{equation}\label{eq:esseen}
 \sup_x|\Prob_{X,r}(S_\chi\le x)-\Prob_r(S\le x)|
 \ll y^{-1}+R^{-20}\log(Ty^2)+\frac1{Tv}\ll\frac1{Tv}.
\end{equation}
Here $\log(Ty^2)\ll\log N\le R$ in every row of the table.
The case $r=0$, $S=Y$, together with the bound on $\PX(\mathcal G^c)$,
gives \eqref{eq:cdf}.

For $r>0$ and any distribution function $F$, integration in either
order gives
\[
 \int_{(u,\infty)}\e^{-r(x-u)}\dd F(x)
 =r\int_0^\infty \e^{-rh}\big(F(u+h)-F(u)\big)\dd h .
\]
This identity excludes an atom at $u$ on both sides. Applying it
to the two distribution functions in \eqref{eq:esseen} costs at most
twice their uniform distance. Undoing the tilt by \eqref{eq:mom}
at $s=r$ and restoring the discarded characters gives
\[
 \PX(S_\chi>u)=\Prob(S>u)
   +O\left(\frac{\e^{-I}}{Tv}+\exp(-c_1 R/\log R)\right).
\]
Since $I$ increases with $r$, Lemma~\ref{lem:variance} allows us
to choose $c$ so small that $I\le c_1 R/(2\log R)$ whenever
$r\le cR^\sigma$. After division by \eqref{eq:saddletail} the
first error is $O(r/T)$ and the second is
\[
 \ll rv\exp(I-c_1R/\log R)
 \ll rv\exp(-c_1R/(2\log R))=o(r/R^\sigma),
\]
since $v\ll1$. This proves \eqref{eq:transfer}. A further decrease of $c$, after the implied
constant is fixed, proves the last assertion.
\end{proof}

\section{Evaluation of the two tails}\label{sec:rates}
We record a form of partial summation that applies to the three
different prime sums below. In this section $P=r^{1/\sigma}$ as
in \eqref{eq:saddle}.

\begin{lemma}\label{lem:pnt}
Suppose $w$ is piecewise $C^1$ on $(0,\infty)$, with finitely many
jumps, bounded one-sided derivatives on compact subintervals, and
\[
 |w(t)|+t|w'(t)|\ll
 \begin{cases}
 t^\alpha&0<t<1,\\
 t^\beta&t>1,
 \end{cases}
 \qquad \alpha>1/\sigma>\beta .
\]
For every fixed positive integer $k$,
\begin{equation}\label{eq:pnt}
 \sum_p w(r/p^\sigma)
 =P\sum_{j=0}^{k-1}\frac{1}{(\log r)^{j+1}}
     \int_0^\infty w(t)(\log t)^j\frac{\dd t}{t^{1+1/\sigma}}
     +O_{w,k,\sigma}\left(\frac{P}{(\log r)^{k+1}}\right).
\end{equation}
\end{lemma}

\begin{proof}
The ranges $p<P^{1/2}$ and $p>P^{3/2}$ contribute
$O(P^{1-\eps})$ for some $\eps>0$, even on replacing primes
by all integers. In the middle range integrate against
$\pi(x)=\Li(x)+O_A(x/(\log x)^A)$. The boundary terms and the
integrals from the error are $O_A(P/(\log P)^A)$ by partial
summation. Indeed $\int_{P^{1/2}}^{P^{3/2}}
x|(\dd/\dd x)w(r/x^\sigma)|\,\dd x\ll P$, and each jump has
weight $O(P)$. In the main integral put $t=r/x^\sigma$. This gives
\[
 P\int_{r^{-1/2}}^{r^{1/2}}
      \frac{w(t)t^{-1-1/\sigma}}{\log r-\log t}\dd t .
\]
Expand the denominator by a finite geometric series. The remainder
is bounded by the absolutely convergent integral with weight
$|\log t|^k$, divided by $(\log r)^{k+1}$ and multiplied by $2P$.
The omitted ends of the coefficient integrals cost a power saving.
\end{proof}

\subsection{The interior of the strip}
\begin{proof}[Proof of Theorem~\ref{thm:strip}]
Take $S=\pm Y$ and $K=K_S$. At an ordinary prime $p$, replacing
$-\log|1-U_pp^{-\sigma}|$ by $\re U_p/p^\sigma$ changes the
logarithm of the moment by $O(rp^{-2\sigma})$. For
$t=r/p^\sigma$, the subsequent removal of a possible mass at zero
changes it by
\[
 \left|\log(1-\delta_p+\delta_p\e^{-f_\pm(t)})\right|
 \ll_g p^{-1}\min(1,t^2).
\]
Here $f_\pm(t)\ge0$ by Jensen's inequality. The exceptional block
costs $O_g(r)$ for $r\ge1$. Combining the estimates gives
\[
 K(r)=\sum_p f_\pm(r/p^\sigma)+O_{g,\sigma}(r).
\]
The functions $f_\pm$ satisfy Lemma~\ref{lem:pnt} with
$\alpha=2$, $\beta=1$. Write $L=\log r$ and let $B_\pm$ be
the integral with $j=1$ in \eqref{eq:pnt}. We shall need the
second term of the derivative in Section~\ref{sec:ratio}.
We have
\begin{align}
 K(r)&=P\left(\frac{A_\pm}{L}+\frac{B_\pm}{L^2}
                 +O\left(L^{-3}\right)\right),\label{eq:Kstrip}\\
 K'(r)&=\frac Pr\left(\frac{A_\pm}{\sigma L}
             +\frac{B_\pm/\sigma-A_\pm}{L^2}
             +O\left(L^{-3}\right)\right).\label{eq:Kpstrip}
\end{align}
Indeed, apply Lemma~\ref{lem:pnt} with $k=4$. The four terms
give a smooth function of $r$ with second derivative
$O(P/(r^2L))$ on $[r/2,2r]$. The remainder is $O(P/L^5)$,
which absorbs $O_{g,\sigma}(r)$ since $\sigma<1$ is fixed.
By convexity the forward and backward difference quotients of
$K$ with step $h=r/L^2$ bracket $K'(r)$. Replacing either quotient
by the derivative of the four main terms costs
\[
 O\left(\frac{hP}{r^2L}+\frac{P}{hL^5}\right)
 =O\left(\frac{P}{rL^3}\right).
\]
Keeping the first two terms of this derivative gives \eqref{eq:Kpstrip}.

Let $r$ be the unique positive solution of $K'(r)=V$, for large $V$.
Taking logarithms in \eqref{eq:Kpstrip} first gives
$\log r=\sigma\log V/(1-\sigma)+O(\log_2 V)$, and then
\begin{equation}\label{eq:rstrip}
 r=\left(\frac{\sigma^2 V\log V}{(1-\sigma)A_\pm}\right)^{\sigma/(1-\sigma)}
       \left(1+O\left(\frac{\log_2 V}{\log V}\right)\right).
\end{equation}
In particular the range \eqref{eq:Vrange} ensures $r\le c'R^\sigma$
with $c'$ as small as required in Theorem~\ref{thm:compare}.
Equations \eqref{eq:Kstrip} and \eqref{eq:Kpstrip} show that
$I=(1-\sigma)rV(1+O(1/\log r))$. By that theorem the negative
logarithm of the arithmetic probability is $I+O(\log r)$.
This proves \eqref{eq:strip}.

If $g$ is even then $-U$ and $U$ have the same law. If $g$ is
odd, for each odd positive integer $j$,
\[
 \E[(\re U)^j]
  =2^{-j}\sum_{\substack{0\le h\le j\\g\mid j-2h}}\binom jh
  \ge0,
\]
with strict inequality at $j=g$. Expanding the exponential gives
$f_+(t)>f_-(t)$ for $t>0$ and proves the assertion about $A_\pm$.
\end{proof}

\subsection{The edge of the strip}
For $\sigma=1$ use the two random variables
\[
 S_+=Y,\qquad S_-=\frac{\log C_g-Y}{b_g}.
\]
In the second variable distribute $\log C_g$ among the independent
blocks as $\log(m_B M_B^{b_g})$. Lemma~\ref{lem:extrema} then makes
the maximum of each block equal to $\log M_B$ for both signs. For
the arithmetic variables make the same affine changes to $Y_\chi$.

\begin{lemma}\label{lem:edge}
For $K_\pm=K_{S_\pm}$ at $\sigma=1$, put
\[
 D_{\pm,1}=\int_0^\infty
       \big(h_\pm'(t)-\one_{t\ge1}\big)\log t\,\frac{\dd t}{t}.
\]
Then
\begin{equation}\label{eq:Kpedge}
 K_\pm'(r)=\log_2 r+\gamma+\frac{D_\pm}{\log r}
                  +\frac{D_{\pm,1}}{(\log r)^2}
                  +O_g\big((\log r)^{-3}\big).
\end{equation}
\end{lemma}

\begin{proof}
We use the tilted mean at each prime. At an ordinary prime $p$
the gap between a maximum and any strictly smaller value is
$\gg_g1/p$. This follows by comparing the distinct real parts
of the roots in the local factor. A possible value at zero also
has such a gap. The finite block has a fixed positive gap to
any nonmaximal value. For $p\le r^{2/3}$ the total error in
replacing every tilted mean by its maximum is therefore
$O_g(\exp(-c_g r^{1/3}))$ after decreasing $c_g$.

Write $Z_+=\re U$ and $Z_-=-\re U/b_g$. For $p>r^{2/3}$ and a
nonzero root, the local variable is $Z_\pm/p+O_g(p^{-2})$.
Indeed the apportioned additive constant for the lower tail is
$O_g(p^{-2})$. The replacement of the variable by its linear term
changes its tilted mean by $O_g(p^{-2}+rp^{-3})$. The first error
bounds the change in value and the second bounds the change in
probabilities, whose relative errors are $O_g(r/p^2)$. The atom
at zero has tilted probability $O_g(1/p)$, since a maximizing root
has original mass bounded below. Omitting it contributes another
$O_g(p^{-2})$ to the mean. The resulting tilted mean is
$h_\pm'(r/p)/p$.

The sum of the last errors is $O_g(r^{-1/3})$. Since
$h_\pm'(t)=1+O_g(\e^{-c_gt})$ as $t\to\infty$, we conclude that
\begin{align*}
 K_\pm'(r)
 &=\sum_{p\le r}-\log(1-1/p)
  +\sum_p\frac{h_\pm'(r/p)-\one_{p\le r}}{p}
  +O_g(r^{-1/3}).
\end{align*}
The first sum is $\log_2 r+\gamma+O((\log r)^{-3})$ by Mertens'
formula with the classical prime number theorem remainder.
Apply Lemma~\ref{lem:pnt} with $k=2$ to
$w(t)=t(h_\pm'(t)-\one_{t\ge1})$ and divide by $r$.
The integrals give $D_\pm$ from \eqref{eq:D} and $D_{\pm,1}$, respectively.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
For either sign let $K=K_\pm$ and solve
$K'(r)=\gamma+\log\tau$. Lemma~\ref{lem:edge} gives
\begin{equation}\label{eq:redge}
 \log r=\tau-D_\pm+O_g(\tau^{-1}).
\end{equation}
In fact $\log r\sim\tau$ first, and exponentiating
$\log\tau=\log_2 r+D_\pm/\log r+O_g((\log r)^{-2})$
then gives the stated precision. Integration of
\eqref{eq:Kpedge} from $2$ to $r$ yields
\[
 rK'(r)-K(r)=\frac r{\log r}
               +O_g\left(\frac r{\log^2 r}\right).
\]
The integral of $\log_2 t$ supplies the leading difference by
integration by parts. For $\tau\le\log R-C$ the saddle is in
the range of Theorem~\ref{thm:compare}, and the logarithm of the
prefactor costs $O(\log r)$. Substitution of \eqref{eq:redge}
proves \eqref{eq:upper1} and \eqref{eq:lower1}. The relative
comparison follows from \eqref{eq:transfer}.
\end{proof}

\section{The difference between the tails}\label{sec:ratio}
Throughout this section $g\ge4$ is even, with any of the three
families and its corresponding constants in \eqref{eq:C}. Put
\[
 S_+=Y,\qquad S_-=\log C_{g,\sigma}-Y,\qquad
 K_\pm(r)=\log\E\e^{rS_\pm},\qquad
 \Delta(r)=K_-(r)-K_+(r).
\]
The assignment of $\log C_{g,\sigma}$ to the blocks in
Lemma~\ref{lem:extrema} makes the maximum of either block variable
equal to $\log M_B$. At $\sigma=1$ these definitions coincide with
those of Section~\ref{sec:rates}.

\subsection{Local comparison}
At an ordinary prime $p\nmid g$ put $x=p^{-\sigma}$.
The law of $U_p$ is invariant under multiplication by $-1$, including
the possible atom at zero. After making this change in the lower tail
only, its local variable and the upper one become
\[
 B_x(u)=\log|1+ux|-\log(1-x^2),\qquad A_x(u)=-\log|1-ux|.
\]
The difference is exactly
\begin{equation}\label{eq:localdiff}
 d_x(u)=B_x(u)-A_x(u)
 =\log\frac{|1-u^2 x^2|}{1-x^2}
 =(1-\re(u^2))x^2+O(x^4).
\end{equation}
It is nonnegative, and vanishes at $u=1$. For $\theta\in[0,1]$
write $A_\theta=A_x+\theta d_x$ and let $\E_{\theta,r}$ denote
expectation with the original local probabilities reweighted
proportionally to $\e^{r A_\theta}$. The notation suppresses $x$.
Both endpoints have a unique maximum at $1$. Uniformly for $u\ne1$
in the support,
\begin{equation}\label{eq:gap}
 A_\theta(1)-A_\theta(u)\gg_g x,\qquad
 A_\theta(u)-A_\theta(1)=x(\re u-1)+O_g(x^2).
\end{equation}
The first estimate follows for small $x$ from the second, and for
the remaining $0<x\le2^{-\sigma}$ by continuity at each of the
finitely many values of $u$ and linearity in $\theta$.

\begin{lemma}\label{lem:delta}
With $P=r^{1/\sigma}$ and $G_g$ as in \eqref{eq:J},
\begin{align}
 \Delta(r)&=\log m_g+
       r\sum_p p^{-2\sigma}G_g(r/p^\sigma)
       +O\left(\frac{P}{r^2\log r}\right),\label{eq:delta}\\
 |\Delta^{(j)}(r)|&\ll \frac{P}{r^{j+1}\log r}
                  \qquad (j=1,2).\label{eq:derivative}
\end{align}
\end{lemma}

\begin{proof}
At $p\mid g$, taken jointly, the leading terms of the two
exponential moments are their common maximum exponential times
the corresponding maximizing probabilities. Their quotient
(lower over upper) is $m_g$ by Lemma~\ref{lem:extrema} and
uniformity on $H_g$ for $\Pp,\Tt$, or the equality of the two
extremal probabilities for $\Ff$. All other contributions, after division by
the maximum exponential, are exponentially small with their first
two derivatives. The block therefore contributes
$\log m_g+O(\e^{-cr})$ to $\Delta(r)$.

For an ordinary prime the difference of the logarithms of the
moments is
\begin{equation}\label{eq:interpolate}
 \Delta_p(r)=r\int_0^1\E_{\theta,r}d_x(U_p)\dd\theta .
\end{equation}
Let $t=rx$. We compare the local tilted weights after dividing by
the weight at $1$. For $u\in\mu_g$, $u\ne1$, the relative weights
at $u$ in the two distributions, the interpolated one and the
linear tilt on $\mu_g$, differ by
\[
 \left|\exp\{r(A_\theta(u)-A_\theta(1))\}
           -\exp\{t(\re u-1)\}\right|
       \ll_g t x\e^{-c t}.
\]
Indeed the two exponents are at most $-ct$ and differ by $O(tx)$.
If the zero atom occurs, its relative weight is
$O_g(p^{-1}\e^{-ct})$. Both normalizing sums are bounded below
by $1$. Since $p^{-1}\le x$, \eqref{eq:localdiff} gives
\[
 \E_{\theta,r}d_x(U_p)
    =x^2G_g(t)+O_g\big(x^3(1+t)\e^{-ct}\big).
\]
Here the error $O(x^4)$ in the local expansion also acquires
exponential decay, since the expansion is exact at the maximum.
Summing \eqref{eq:interpolate} proves \eqref{eq:delta}. More explicitly,
for $l>1/\sigma$ Lemma~\ref{lem:pnt} gives
\begin{equation}\label{eq:expbound}
 \sum_p p^{-l\sigma}(1+r p^{-\sigma})^j
                    \e^{-cr p^{-\sigma}}\ll_{l,j,c}
            \frac{P}{r^l\log r}
 \qquad (j=0,1,2).
\end{equation}
Use $l=3$ for the remainder. Adding the primes dividing $g$ to the
prime sum changes it by an exponentially small quantity.

For the derivatives it is convenient to differentiate the
interpolation of the mean and variance. At a single prime,
\begin{align*}
 \frac{\partial}{\partial\theta}\E_{\theta,r}A_\theta
 &=\E_{\theta,r}d_x+r\Cov_{\theta,r}(A_\theta,d_x),\\
 \frac{\partial}{\partial\theta}\Var_{\theta,r}A_\theta
 &=2\Cov_{\theta,r}(A_\theta,d_x)
   +r\Cov_{\theta,r}\big((A_\theta-\E_{\theta,r}A_\theta)^2,d_x\big).
\end{align*}
By \eqref{eq:gap}, the mass off $1$ is $O_g(\e^{-ct})$.
The oscillation of $A_\theta$ is $O_g(x)$, and $d_x(1)=0$.
The right sides are consequently $O_g(x^2(1+t)\e^{-ct})$
and $O_g(x^3(1+t)\e^{-ct})$, respectively. Integration in $\theta$
and \eqref{eq:expbound} prove \eqref{eq:derivative}.
\end{proof}

\subsection{Matching the saddle points}
The following estimate retains the prime sum itself. If $r=o(R^\sigma)$,
its error in the logarithm tends to zero even in the interior of
the strip.

\begin{proposition}\label{prop:fine}
In any applicable row of Table~\ref{tab:range} with even $g\ge4$,
let $V\to\infty$ in
\eqref{eq:Vrange} when $\sigma<1$, or let $V=\gamma+\log\tau$
with $\tau\to\infty$ and $\tau\le\log R-C$ when $\sigma=1$.
Define $r$ by $K_+'(r)=V$ and put $P=r^{1/\sigma}$. Then
\begin{align}
 \log\frac{\Psi_X(V)}{\Phi_X(V)}
 &=\log m_g+r\sum_p\frac{G_g(r/p^\sigma)}{p^{2\sigma}}
 \notag\\[-2pt]
 &\quad+O\left(\frac{P}{r^2\log r}
          +\sqrt{\frac{\log r}{P}}+\frac{r}{R^\sigma}\right).
 \label{eq:fine}
\end{align}
In particular, for each fixed integer $k\ge1$,
\begin{align}
 \log\frac{\Psi_X(V)}{\Phi_X(V)}
 &=\log m_g+\frac{P}{r}\sum_{j=0}^{k-1}
      \frac{J_{g,\sigma,j}}{(\log r)^{j+1}}
 +O_{g,\sigma,k}\left(\frac{P}{r(\log r)^{k+1}}+\frac{r}{R^\sigma}\right),
 \label{eq:series}\\
 J_{g,\sigma,j}&=\int_0^\infty G_g(t)t^{1-1/\sigma}(\log t)^j\dd t .
 \notag
\end{align}
\end{proposition}

At $\sigma=1$ the two errors in \eqref{eq:series} are
$O_{g,k}(\tau^{-k-1}+\e^\tau/R)$ by \eqref{eq:redge}.
The remainder is therefore $o(\tau^{-k})$ if
$\tau^k\e^\tau=o(R)$, and $O_{g,k}(\tau^{-k-1})$ if
$\tau^{k+1}\e^\tau\ll R$. In the strip $\sigma<1$, the scale
$P/(r(\log r)^{k+1})$ tends to infinity for every fixed $k$.
To distinguish the constant $\log m_g$ with an $o(1)$ error when
$r=o(R^\sigma)$, one can retain the prime sum in \eqref{eq:fine}.

\begin{proof}
Let $s$ be the saddle for $K_-$, so that $K_-'(s)=V$.
Equations \eqref{eq:derivative} and \eqref{eq:variance} imply
\[
 |K_-'(r)-V|\ll \frac{P}{r^2\log r},
 \qquad K_-''(w)\asymp\frac{P}{r^2\log r}
                  \quad(r/2\le w\le 2r).
\]
By monotonicity and integration over an interval of sufficiently
large fixed length on either side of $r$, we obtain $s=r+O(1)$.
In particular both saddles are in the comparison range after
adjusting the upper endpoint. Write
$I_+=rV-K_+(r)$ and $I_-=sV-K_-(s)$. Taylor expansion about the
stationary point $s$ gives, for some $w$ between $r$ and $s$,
\[
 I_+-I_-=\Delta(r)-\tfrac12(s-r)^2 K_-''(w)
        =\Delta(r)+O\left(\frac{P}{r^2\log r}\right).
\]
Moreover \eqref{eq:derivative} for $j=2$ and the bound on $K_-'''$
in Lemma~\ref{lem:variance} show that
\[
 \frac{s\sqrt{K_-''(s)}}{r\sqrt{K_+''(r)}}=1+O(1/r).
\]
Apply \eqref{eq:transfer} and \eqref{eq:saddletail} at the two
saddles. The logarithmic errors are
$O(r/R^\sigma+\sqrt{\log r/P})$, which absorb $O(1/r)$ since
$\sigma>1/2$. Lemma~\ref{lem:delta} proves \eqref{eq:fine}.

Finally $G_g$ and $G_g'$ decay exponentially and are bounded at
zero. Apply Lemma~\ref{lem:pnt} to $w(t)=t^2G_g(t)$ and divide
by $r$. Because $1/2<\sigma\le1$ is fixed, the first two errors
in \eqref{eq:fine} are $O_{g,\sigma,k}(P/(r(\log r)^{k+1}))$.
This proves \eqref{eq:series}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratio}]
Write $L=\log r$ at the upper saddle. For $1/2<\sigma<1$ abbreviate
$a=1/\sigma$, $A=A_+$, $B=B_+$, $J=J_{g,\sigma}$ and
$J_1=J_{g,\sigma,1}$. By \eqref{eq:series} with $k=2$ and
\eqref{eq:Kpstrip},
\begin{align*}
 \log\frac{\Psi_X(V)}{\Phi_X(V)}
 &=\frac Pr\left(\frac J L+\frac{J_1}{L^2}+O(L^{-3})\right),\\
 V&=\frac Pr\left(\frac{aA}L+\frac{aB-A}{L^2}+O(L^{-3})\right).
\end{align*}
The bounded terms $\log m_g$ and $O(r/R^\sigma)$ are absorbed
since $P/(rL^3)\to\infty$. Dividing the two expansions gives
\[
 \frac1V\log\frac{\Psi_X(V)}{\Phi_X(V)}
 =\frac{J}{aA}\left(1-\frac1L
   \left(\frac{aB-A}{aA}-\frac{J_1}J\right)+O(L^{-2})\right).
\]
The expression in parentheses multiplying $1/L$ equals
$\partial_a\log(J/(aA))$ by differentiation under the integral.
Since $(a-1)L=\log V+O(\log_2 V)$ by \eqref{eq:rstrip}, this
proves \eqref{eq:ratio}.

At $\sigma=1$ we have $P=r$. Integrating by parts separately
below and above $1$ gives
\[
 D_+=-\mu,\qquad D_{+,1}=-\tfrac12(\mu^2+v_*).
\]
Here the primitive of $f_+''$ is taken to be $f_+'$ below one and
$f_+'-1$ above one. By \eqref{eq:Kpedge},
\[
 \log\tau=\log L-\frac\mu L-\frac{\mu^2+v_*}{2L^2}
             +O_g(L^{-3}).
\]
Exponentiating gives $\tau=L-\mu-v_*/(2L)+O_g(L^{-2})$, whence
\[
 L=\tau+\mu+\frac{v_*}{2\tau}+O_g(\tau^{-2}).
\]
Write $J_j=J_{g,1,j}$. Substitution in \eqref{eq:series} with
$k=3$ gives
\begin{align*}
 \log\frac{\Psi_X(V)}{m_g\Phi_X(V)}
 &=\frac{J_0}L+\frac{J_1}{L^2}+\frac{J_2}{L^3}
       +O_g\left(L^{-4}+\frac rR\right)\\
 &=\frac{J_0}{\tau}+\frac{J_1-\mu J_0}{\tau^2}
       +\frac{J_2-2\mu J_1+(\mu^2-v_*/2)J_0}{\tau^3}
       +O_g\left(\tau^{-4}+\frac{\e^\tau}{R}\right).
\end{align*}
This is \eqref{eq:ratio1}.
\end{proof}

\subsection{Signs of the correction terms}\label{sec:signs}
\begin{proof}[Proof of Theorem~\ref{thm:signs}]
Write $g=2q\ge4$, $x=\re U$, $Z(t)=\E\e^{tx}$,
$f=\log Z$ and $m=f'$. We first show that
\[
 H(t)=\frac{tG_g(t)}{2m(t)}
     =\frac{t\,\E[(1-x^2)\e^{tx}]}{\E[x\e^{tx}]}
\]
decreases strictly from $1$ to $0$ on $(0,\infty)$.

Put $u_n=\E x^{2n}$. The ratios of the coefficients of $t^{2n-1}$
in the numerator and denominator are
$h_n=(2n-1)(u_{n-1}-u_n)/u_n$ for $n\ge1$. Let
\[
 p_{n,j}=4^{-n}\binom{2n}{n+qj}\quad(j\in\Z),
 \qquad u_n=\sum_j p_{n,j},
\]
where a binomial coefficient outside its range is zero. Expanding
$\E\cos^{2n}(\arg U+\theta)=\sum_j p_{n,j}\e^{2iqj\theta}$
and taking two derivatives at $\theta=0$ gives
\[
 1-h_n=\frac{2q^2}{n u_n}\sum_j j^2 p_{n,j}.
\]
Thus $0\le h_n\le1$. If $3n+2\le2q^2$, then for $j\ne0$ with
$p_{n,j}>0$,
\[
 \frac{p_{n+1,j}}{p_{n,j}}
 =\frac{(n+1)(2n+1)}{2((n+1)^2-q^2j^2)}\ge\frac{n+1}{n}.
\]
Since $u_{n+1}\le u_n$, this proves $h_{n+1}\le h_n$.
If $3n+2>2q^2$, use $x^2\le\cos^2(\pi/q)$ whenever $x^2<1$.
Then $u_n-u_{n+1}\le\cos^2(\pi/q)(u_{n-1}-u_n)$, and
$h_{n+1}\le1$ gives $u_n/u_{n+1}\le(2n+2)/(2n+1)$. Hence
\[
 h_{n+1}\le h_n\,\frac{2n+2}{2n-1}\cos^2(\pi/q)\le h_n,
\]
since $(2n+2)\sin^2(\pi/q)\ge 4(2n+2)/q^2>3$.
Now $H(t)$ is the mean of $h_n$ with weights proportional to
$u_nt^{2n-1}/(2n-1)!$. Its derivative with respect to $\log t$
is the covariance of $h_n$ and $2n-1$, strictly negative since
$h_1=1$ and $h_q<1$. The limit at infinity follows from
$m(t)\to1$ and the exponential decay of $G_g$.

\head{The strip}
For $1<a=1/\sigma<2$ abbreviate $A=A_+$, $B=B_+$, $J=J_{g,\sigma}$
and $J_1=J_{g,\sigma,1}$. Integrating by parts gives
\[
 \int_0^\infty m(t)t^{-a}\dd t=aA,\qquad
 \int_0^\infty m(t)t^{-a}\log t\dd t=aB-A .
\]
Let $\nu$ be the probability measure with density $m(t)t^{-a}/(aA)$.
Since $J/(aA)=2\E_\nu H$, we have
\[
 \frac{\dd}{\dd a}\log\frac{J}{aA}
 =\frac{aB-A}{aA}-\frac{J_1}{J}
 =-\frac{\Cov_\nu(H,\log t)}{\E_\nu H}>0 .
\]
Differentiation is justified locally in $1<a<2$ by
$m(t)\sim t/2$ at zero and $m(t)\to1$ at infinity.
These estimates also show that $\nu$ concentrates at infinity as
$a\downarrow1$ and at zero as $a\uparrow2$. This proves both
limits and the sign of $b_{g,\sigma}$.

\head{The endpoint}
Put $J=J_{g,1}$ and $\mu=\int_0^\infty m'(t)\log t\dd t=-D_+$,
the last identity following by integration by parts at $1$.
Since $G_g=2(1-m^2-m')$ and
$\int_0^\infty(1-m)\dd t=\lim_{T\to\infty}(T-f(T))=\log g$,
\[
 J=4\log g-2-2\int_0^\infty(1-m(t))^2\dd t .
\]
The bound $H\le1$ gives $m'\ge1-m^2-m/t$. For
$W=\sqrt{t^2+9/4}$ and $h=t/(W+1/2)$ we have
\[
 h'=\frac{1/2+9/(4W)}{(W+1/2)^2}
 \le\frac{2}{(W+1/2)^2}=1-h^2-h/t.
\]
Thus $m\ge h$ by multiplying the differential inequality for $m-h$
by $t\exp(\int_0^t(m(u)+h(u))\dd u)$.

Let $B_0=\int_0^\infty \dd t/(W(W+1/2))
=\sqrt2\arctan(1/\sqrt2)$ by the substitution $u=t/(W+3/2)$.
Then $0.870<B_0<0.871$ by the alternating series for the arctangent.
We obtain
\begin{align*}
 \mu &\le \lim_{T\to\infty}
       \left(\log T-\int_0^T h(t)\frac{\dd t}{t}\right)
       =\log(3/4)+B_0/2<0.15,\\
 \int_0^\infty(1-h)^2\dd t
       &=\frac72+\log(3/8)-\frac74 B_0<1.
\end{align*}
Indeed $h/t=1/W-1/(2W(W+1/2))$. For the second integral use
$(1-h)^2=2(1-h)-(1-h^2)$ and
\begin{align*}
 \int_0^T h(t)\dd t&=W(T)-\frac32-\frac12\log\frac{W(T)+1/2}{2},\\
 1-h^2&=\frac ht+\frac{9}{4W(W+1/2)}-\frac{h'}2 .
\end{align*}

By symmetry, $\E[x^2\e^{tx}]/Z(t)=\E[x^2\cosh(tx)]/\E\cosh(tx)
\ge \E x^2=1/2$, since both factors increase with $|x|$.
Thus $0\le G_g\le1$. Integrating
$(G_g(t)-\one_{t<J})\log(t/J)\ge0$ gives
\[
 J_{g,1,1}\ge\int_0^J\log t\dd t=J(\log J-1).
\]
For $g\ge6$ we have $J>4\log g-4\ge4\log6-4>\e^{1.15}$.
It follows that $J_{g,1,1}-J\mu>0$. For $g=4$,
$G_4=2m'$ as shown below, so $J_{4,1,1}-J\mu=0$.

\head{The third coefficient}
The density $G_g(t)/J$ is decreasing. Indeed the derivative of the
mean of $x^2$ under weights $\cosh(tx)$ is its covariance with
$x\tanh(tx)$, which is nonnegative since both increase with $|x|$.
Consequently a variable $T$ with this density has the same law as
$SU_0$, where $U_0$ is uniform on $(0,1)$ and independent of $S$
with density $-sG_g'(s)/J$. This follows by integrating the latter
density against $\one_{0<t<s}/s$. In particular
$\Var(\log T)\ge\Var(\log U_0)=1$ and
\[
 \frac{\lambda_g^*}{J}
   =\Var(\log T)+(\E\log T-\mu)^2-\tfrac12v_*
   \ge 1+(\kappa_g^*/J)^2-\tfrac12v_* .
\]

To estimate $v_*$, first note that $m(t)\le t/2$. Comparing the
coefficients of $Z'$ and $tZ/2$ reduces this to
$2u_n\le(2n-1)u_{n-1}$, with equality at $n=1$.
Also $t(1-m(t))\le t(1-h(t))<7/10$, since
$W\le t+9/(8t)$ gives
\[
 t(1-h(t))\le\frac{t/2+9/8}{t+1/2+9/(8t)}<\frac7{10}.
\]
Integration by parts now gives
\[
 v_*\le\int_0^\infty m'(t)(\log t)^2\dd t
 =2\int_0^1 m(t)\frac{-\log t}t\dd t
  +2\int_1^\infty(1-m(t))\frac{\log t}t\dd t
 \le1+\frac75=\frac{12}5.
\]
For $g\ge10$ we have $\kappa_g^*/J\ge\log J-1-\mu
>\log(4\log10-4)-1.15>0.49$, which suffices.

For $g=6,8$ we improve the bound on the second integral above.
Set $d_j=1-\cos(2\pi j/g)$ for $1\le j<g$. Retaining just
$\e^t$ in the denominator of $1-m(t)$ after cancelling the
common factor $1/g$ gives $1-m(t)\le\sum_j d_j\e^{-d_jt}$.
Since $(\log t)/t$ decreases for $t\ge6$, we obtain
\[
 v_*\le1+\frac75\left(1-\frac{1+\log6}{6}\right)
       +\frac{2\log6}{6}\sum_{j=1}^{g-1}\e^{-6d_j}<2 .
\]
Indeed the last sum is at most
$2\e^{-6(1-1/\sqrt2)}+5\e^{-6}<0.36$. This proves positivity
in both cases. Finally $G_4=2m'$ gives $\lambda_4^*=v_*>0$.
\end{proof}

\subsection{The quartic case}\label{sec:quarticproof}
\begin{proof}[Proof of Corollary~\ref{cor:quartic}]
The real part of a uniform fourth root of unity takes the values
$1,0,-1$ with probabilities $1/4,1/2,1/4$, respectively. Thus
\[
 f(t):=f_+(t)=2\log\cosh(t/2),\qquad
 G_4(t)=\frac{1}{\cosh^2(t/2)}=2f''(t).
\]

\head{The strip}
Write $a=1/\sigma\in(1,2)$. Two integrations by parts give
\[
 J_{4,\sigma}=2\int_0^\infty f''(t)t^{1-a}\dd t
    =2(a-1)\int_0^\infty f'(t)t^{-a}\dd t
    =2a(a-1)A_+(4,\sigma).
\]
The boundary terms vanish since $f(t)\ll\min(t^2,t)$ and
$f'(t)\ll\min(t,1)$. Thus $c_{4,\sigma}=2(a-1)$ and
$b_{4,\sigma}=1$, which proves \eqref{eq:qstrip}.

\head{The point $\sigma=1$}
The two densities $G_4/J_{4,1}$ and $f''$ coincide, and
$J_{4,1}=2$. Hence
\[
 J_{4,1,1}=2\mu,\qquad J_{4,1,2}=2(\mu^2+v_*).
\]
In the substitution $L=\tau+\mu+v_*/(2\tau)+O(\tau^{-2})$
the quadratic coefficient is $2\mu-2\mu=0$. The cubic one is
\[
 2(\mu^2+v_*)-4\mu^2+2(\mu^2-v_*/2)=v_*.
\]
Thus $\kappa_4^*=0$, $\lambda_4^*=v_*$ and \eqref{eq:ratio1} reads
\[
 \log\frac{\Psi_X(V)}{\Phi_X(V)}
 =\frac2\tau+\frac{v_*}{\tau^3}
       +O\left(\tau^{-4}+\frac{\e^\tau}{R}\right).
\]
Since $\e^\tau/R$ is bounded, exponentiation gives the coefficients
$2$ and $4/3+v_*$ of $\tau^{-2}$ and $\tau^{-3}$ in the ratio.

To evaluate $v_*$, consider the Mellin integral
\[
 \mathcal M(s)=\int_0^\infty t^s f''(t)\dd t
 =2\Gamma(1+s)(1-2^{1-s})\zeta(s).
\]
The identity follows for $\re s>1$ by integrating
$f''(t)=2\sum_{n\ge1}(-1)^{n-1}n\e^{-nt}$ term by term, and
continues to $\re s>-1$. By the functional equation of $\zeta$
and the reflection formula for $\Gamma$, near $s=0$ we have
\[
 \mathcal M(s)=\frac{(2-2^s)\pi^s}{\cos(\pi s/2)}
                  \big(-s\zeta(1-s)\big).
\]
Since $-s\zeta(1-s)=1-\gamma s-\gamma_1s^2+O(s^3)$, we find
\[
 v_*=(\log\mathcal M)''(0)
     =\frac{\pi^2}{4}-2(\log 2)^2-2\gamma_1-\gamma^2 .
\]
This proves \eqref{eq:qedge}.
\end{proof}

\subsection{The effect of changing the threshold}
At precisely reciprocal thresholds the dominant tail changes.
Corollary~\ref{cor:reciprocal} gives the comparison on a larger
logarithmic scale than \eqref{eq:ratio}.

\begin{corollary}\label{cor:reciprocal}
Under the hypotheses of Theorem~\ref{thm:ratio}(i), with the
constant in \eqref{eq:Vrange} sufficiently small, we have
\[
 \log\frac{\PX(|L(\sigma,\chi)|>\e^V)}
                {\PX(|L(\sigma,\chi)|<\e^{-V})}
 \sim r\log C_{g,\sigma},\qquad K_+'(r)=V .
\]
\end{corollary}

\begin{proof}
Let $h=\log C_{g,\sigma}>0$. The denominator is $\Psi_X(V+h)$.
The upper rate $I_+(u)$ has derivative $r(u)$, the solution of
$K_+'(r(u))=u$. By \eqref{eq:rstrip},
$r(u)\sim r(V)$ uniformly for $V\le u\le V+h$. Integrating and
using Theorem~\ref{thm:compare} at both endpoints gives
$\log(\Phi_X(V)/\Phi_X(V+h))\sim hr(V)$.
By \eqref{eq:ratio}, replacing $\Phi_X(V+h)$ by $\Psi_X(V+h)$
changes this logarithm by $O(V)=o(r(V))$. This proves the claim.
\end{proof}

\section{Prime conductors without GRH}\label{sec:primeeven}
Throughout this section the family is $\Pp(X)$. We use local
notation for the two scales, writing
\[
 R=R_*=\sqrt{N\log N},\qquad D=N/R\sim R/(2\log R).
\]
This choice balances the error from a zero-free region of width
$\asymp 1/R$ against the coefficient norms in
Section~\ref{sec:moments}, whose logarithms are $O(\lambda R/\log R)$.
We retain the possible real zero in the arithmetic average.

\subsection{A prime ideal estimate with one exceptional character}
Fix $B>0$. We prove that for some $\delta>0$, uniformly for
$P^+(n)\le N^B$ and $\log n\le R$,
\begin{equation}\label{eq:perturbed}
 \EX\chi(n)=\E\big[(1-wU(n_*))U(n)\big]+O(\e^{-\delta D}).
\end{equation}
Here $w=0$ and $n_*=1$ unless a single nonprincipal quadratic
character occurs among the $\xi_n$ with a zero as specified below.
In particular $w=0$ for odd $g$. Otherwise $0<w<1$, the random
variable $U(n_*)$ is a uniform sign and, with $m=P^+(n_*)$,
\begin{equation}\label{eq:excsize}
 m\gg_g\log N,\qquad 1-w\gg_g \e^{-C_g' m}.
\end{equation}

By \eqref{eq:conductor} the conductor norms are at most $\e^{A R}$
for a fixed $A=A(g)$. Put $T=\e^D$ and $h=c_*/R$, with $c_*>0$
sufficiently small. By the Hecke zero-free region
\cite[Theorem~2.3.1]{Kai}, in
\[
 \re s\ge1-10h,\qquad |\im s|\le T+1
\]
the nonprincipal primitive characters under consideration have at
most one exceptional zero, simple and real, of a real character
$\xi_*$. Indeed, given two such characters, induce them to the
least common multiple of their finite conductors, of norm at most
$\e^{2AR}$, including all real places in the modulus. They remain
distinct, and the added Euler factors are nonzero in this region.
Since $D=o(R)$, the same zero-free region applies to this common
modulus after choosing $c_*$ sufficiently small. This argument also
works with any prescribed fixed enlargement of $A$.

Simplicity and uniqueness for real characters also
follow from the standard logarithmic derivative formula. Let $L$ be a
quadratic extension of $K$ arising here or the compositum of two
such extensions. Then
the conductor--discriminant formula gives $\log|\Delta_L|\ll_g R$.
For real $1<u<2$ the completed zeta function gives
\[
 \sum_{\rho_L}\re\frac1{u-\rho_L}
 \le\frac1{u-1}+O_g(R),
\]
summing over nontrivial zeros with multiplicity. Here we used
$\zeta_L'(u)/\zeta_L(u)\le0$ and bounded degree.
Two real zeros in $[1-10h,1)$, including a possible double zero,
would contribute at least $2/(u-1+10h)$. Taking $u=1+30h$
contradicts this bound for sufficiently small $c_*$. The
factorization of $\zeta_L$ over $K$ includes each quadratic
factor in question.

Write $\beta$ for the exceptional zero when present. For a
nonprincipal $\xi_n$ let $e$ be one if $\xi_n=\xi_*$ and zero
otherwise, omitting all terms involving $\beta$ in the latter case.
For $|t|\le T$ consider
\[
 F(s)=L_K(s,\xi_n)/(s-\beta)^e,\qquad s_0=1+2h+it .
\]
On $|s-s_0|\le7h$ this function is holomorphic and nonvanishing,
with $\log |F(s)|\le C_g' R$ by polynomial growth in the conductor
and height. For $|s-\beta|<h$ the upper bound follows by the
maximum principle on the circle of radius $h$ about $\beta$.
Also $|F(s_0)|\gg_g h/(T+2)$ by the Euler product.
Applying Borel--Carath\'eodory to $\log(F(s)/F(s_0))$ with value
zero at the centre, and then Cauchy's estimate, gives
\[
 \frac{L_K'}{L_K}(s,\xi_n)=\frac{e}{s-\beta}+O_g(R^2)
 \qquad (|s-s_0|\le4h)
\]
away from the possible pole.

Apply truncated Perron inversion to $-L_K'/L_K$ at a half-integer
$x\asymp X$ on the line $1+1/N$ up to height $T$. The coefficients
at rational integers $k$ are $O_g(\log k)$, so the truncation costs
$O_g(XN^2/T)$. Shift to $1-jh$, choosing $j=1$ or $2$ so that
the new line is at distance at least $h/2$ from $\beta$.
The three new sides cost
\[
 \ll_g XR^2\big(\e^{-Nh}\log T+1/T\big).
\]
If the pole is crossed, its contribution is $-x^\beta/\beta$.
Otherwise $x^\beta\ll X\e^{-Nh}$ when $e=1$, so we may include
the same term within the error. Removing higher prime powers at
cost $O_g(\sqrt X N^2)$ gives, for some $\delta>0$,
\[
 \sum_{\N\oo\le x}\xi_n(\oo)\log\N\oo
   =-e\,\frac{x^\beta}{\beta}+O_g(X\e^{-\delta D}).
\]
The estimate extends to all $x\asymp X$ by rounding. Partial
summation and the prime number theorem for the fixed progression
$1\bmod g$, with remainder $O_g(X\exp(-c_g\sqrt N))$, now give,
on decreasing $\delta$,
\[
 \EX\chi(n)=-e w+O_g(\e^{-\delta D}),\qquad
 w=\frac{\displaystyle\int_X^{2X}t^{\beta-1}\dd t/\log t}
         {\displaystyle\int_X^{2X}\dd t/\log t}
\]
when the exceptional zero is present. We used the prime ideal
description in Section~\ref{sec:arithmetic}. For principal $\xi_n$
the arithmetic mean is exactly one.

If $\xi_*$ occurs, choose $n_*$ representing it and reduce its
prime exponents modulo $g$. By \eqref{eq:orth},
$\E U(n_*)=0$, $U(n_*)^2=1$ almost surely and
$\E[U(n_*)U(n)]=\one_{\xi_n=\xi_*}$, since
$\xi_{n_*n}=\xi_{n_*}\xi_n$ as primitive characters.
This proves \eqref{eq:perturbed}.

To prove \eqref{eq:excsize}, let $Q=\N\mathfrak f_{\xi_*}$.
Then $\log Q\ll_g m$ by \eqref{eq:conductor} and
$\log n_*\le g\sum_{p\le m}\log p\ll_g m$.
The quadratic extension $L/K$ cut out by $\xi_*$ satisfies
$|\Delta_L|=|\Delta_K|^2 Q$. The analytic class number formula gives
\[
 L_K(1,\xi_*)=
 \frac{\operatorname{Res}_{s=1}\zeta_L(s)}
      {\operatorname{Res}_{s=1}\zeta_K(s)}
 \gg_g Q^{-1/2}.
\]
Indeed, in bounded degree the number of roots of unity is bounded
and regulators are bounded below. For the latter assertion, the
shortest nonzero vector in the logarithmic unit lattice has length
bounded below by finiteness of algebraic integers of bounded degree
with all conjugates bounded. Packing balls in the span of the lattice
then bounds its covolume from below. By convexity and Cauchy's
estimate, $|L_K'(u,\xi_*)|\ll_g Q^{O_g(1)}$ for $3/4\le u\le1$.
Thus $Q^{-O_g(1)}\ll_g1-\beta\le 10h$, proving $m\gg_g\log N$.
Since $w\le X^{\beta-1}$, this also proves the lower bound for $1-w$.
For large $X$ we have $m\nmid g$, and the exponent of $m$ in $n_*$
must be $g/2$ by \eqref{eq:orth} applied to $n_*^2$.

\subsection{Logarithmic rates in the presence of a real zero}
\begin{proof}[Proof of Theorem~\ref{thm:primerates}]
Take $S_\chi=aY_\chi+b$ and $S=aY+b$ as in
Theorem~\ref{thm:compare}, and retain the notation of
\eqref{eq:saddle} for the original model. Set
$w=0$ if an exceptional character occurs with $m>y$, where $y$
is the cutoff of Lemma~\ref{lem:short}.
This leaves the expectations of all functions of primes up to $y$
unchanged by independence at $m$. Write
$\E^\circ F=\E[(1-wU(n_*))F]$ for the probability law in
\eqref{eq:perturbed}. In the tilted original model put
\[
 q(r)=\e^{-K(r)}\E^\circ\e^{rS}
      =1-w\E_r U(n_*) .
\]
For $r\ge1$ we have
\begin{equation}\label{eq:costprime}
 \e^{-C r^{1/(1+\sigma)}}\ll q(r)\le2 .
\end{equation}
Indeed $q(r)\ge1-w$. If $w>0$, condition under $\Prob_r$ on all
coordinates except $U_m$. The two signs of $U_m^{g/2}$ each have
conditional probability $\gg_g\exp(-C r/m^\sigma)$ since the
oscillation of the local summand is $O(m^{-\sigma})$.
Hence $q(r)\ge\Prob_r(U(n_*)=-1)\gg_g\exp(-C r/m^\sigma)$.
Combining this with \eqref{eq:excsize} and
$\min(m,r/m^\sigma)\le r^{1/(1+\sigma)}$ proves \eqref{eq:costprime}.

We detail the changes to Section~\ref{sec:moments}. Use
\eqref{eq:perturbed} with the smoothness bound $N^{B+1}$ there.
With $z=\lambda R$ and $M=z/\log z\sim2\lambda D$,
\eqref{eq:norm} holds with $\E^\circ$ in place of $\E$.
Keep $A_r$ normalized by the original model. Every nonnegative
model expectation used as an upper bound in \eqref{eq:bad} and
\eqref{eq:L2} increases by at most a factor of two. In particular
$\EX A_r\le 2+O(\e^{-10M})$, which suffices in \eqref{eq:remainder}.
The exceptional set in Lemma~\ref{lem:short} is still negligible
since $M=o(N)$. Thus exactly the polynomial comparison in the proof
of Proposition~\ref{prop:mom} gives a common
set $\mathcal G$ with $\PX(\mathcal G^c)\ll\e^{-cM}$ and
\[
 \EX[\one_{\mathcal G}\e^{sS_y}]
   =\E^\circ\e^{sS_y}+O(\e^{K(r)-cM})
 \qquad(r=\re s\ge1,\ |s|\le c_0 R^\sigma).
\]
The cost of restoring the normalization is $\exp(O(M/W))$
as before. The primes above $y$ are independent of the correction.
Completing the product multiplies the model moment by
$1+O(N^{-30})$. At $s=r$, \eqref{eq:costprime} and
$R^{\sigma/(1+\sigma)}=o(M)$ therefore give
$\EX[\one_{\mathcal G}\e^{rS_y}]\ll q(r)\e^{K(r)}$.
Using this real estimate in \eqref{eq:short}, and
$|\E^\circ\e^{sS_y}|\le \E^\circ\e^{rS_y}$, gives the uniform bound
\begin{equation}\label{eq:correctedmoment}
 \EX[\one_{\mathcal G}\e^{sS_\chi}]
 =\E^\circ\e^{sS}+O\big(N^{-20}q(r)\e^{K(r)}\big).
\end{equation}
In particular
\[
 H(r):=\log\EX[\one_{\mathcal G}\e^{rS_\chi}]
      =K(r)+O\big(r^{1/(1+\sigma)}\big).
\]

We claim, uniformly for $r\to\infty$ and $r\le cR^\sigma$ with
$c$ small enough, that
\begin{equation}\label{eq:primepowererror}
 -\log\PX(S_\chi>u)
 = I+O\left(\sqrt{\frac{P r^{1/(1+\sigma)}}{\log P}}\right).
\end{equation}
Put $B_r=r^{1/(1+\sigma)}$ and $h=A\sqrt{B_r}/v$ for a large fixed
$A$. By \eqref{eq:variance}, $h=o(r)$ and $K''(t)\asymp v^2$ for
$r\le t\le r+2h$. Give the characters in $\mathcal G$ weights
proportional to $\e^{(r+h)S_\chi}$. The probabilities under these
weights of $S_\chi\le u$ and $S_\chi\ge K'(r+2h)$ are at most
\[
 \exp\big(H(r)-H(r+h)+hu\big),\qquad
 \exp\big(H(r+2h)-H(r+h)-hK'(r+2h)\big),
\]
respectively. Each exponent is $\le-c'h^2v^2+O(B_r)$ by the
estimate for $H$ and Taylor's formula. For large $A$ the intervening
open interval therefore has probability at least $1/2$. Removing
the weights gives
\[
 \PX(S_\chi>u)\ge
 \tfrac12\exp\big(H(r+h)-(r+h)K'(r+2h)\big)
 \ge \exp\big(-I-O(rhv^2+B_r)\big).
\]
Conversely, Markov's inequality on $\mathcal G$ gives the upper
bound $\exp(-I+O(B_r)) + O(\e^{-c'M})$. Decrease the constant in
$r\le c R^\sigma$ so that $I\le c'M/2$ by Lemma~\ref{lem:variance}.
This proves \eqref{eq:primepowererror} since $rhv^2\asymp
\sqrt{P B_r/\log P}$ dominates $B_r$.

The error in \eqref{eq:primepowererror} is
$o(P/(\log P)^k)$ for every fixed $k$. Taking $S=\pm Y$ in the
strip and $S=Y,(\log C_g-Y)/b_g$ at one, the saddle evaluations
in Section~\ref{sec:rates} now give \eqref{eq:strip},
\eqref{eq:upper1} and \eqref{eq:lower1} with the asserted ranges.
\end{proof}

\begin{remark}
For each fixed $H>1$ there are arbitrarily large $Z$ such that the
full comparison of Theorem~\ref{thm:compare} holds for even orders
at this longer scale throughout $Z\le X\le Z^H$, with constants
allowed to depend on $H$. To see this, choose $c_*$ sufficiently
small in terms of $H$ and $g$. If exceptional zeros occur for
arbitrarily large $X$, take one such $\beta$ and choose $Z$ by
$R(Z)=20c_* /(1-\beta)$. Then $Z>X$, and this zero lies outside
the exceptional region from $Z$ onwards. A new exception for
$Z\le X'\le Z^H$ would give two zeros with
$1-\re s\le20c_*/R(Z)$ for characters of conductor norms at most
$\exp(2A\sqrt H R(Z))$. The common modulus argument above excludes
this, since $R(Z^H)\le2\sqrt H R(Z)$ for large $Z$.
If exceptions cease altogether, the conclusion is immediate.
In either case \eqref{eq:perturbed} with $w=0$ suffices in
Sections~\ref{sec:moments}--\ref{sec:tilt}.
\end{remark}

\subsection{Paired tails when four divides the order}\label{sec:pairedprime}
We prove Theorem~\ref{thm:primepaired}. We first identify the possible
exceptional character more precisely. We then estimate the effect
of the correction on the tilted density and on the two moment
generating functions. Throughout this proof $4\mid g$.

\begin{lemma}\label{lem:descent}
If the exceptional character in \eqref{eq:perturbed} occurs,
then after reduction of the exponents we have $n_*=d^{g/2}$ with
$d$ squarefree. In particular, $U(n_*)$ is unchanged when all the
$U_p$ are replaced by $-U_p$.
\end{lemma}

\begin{proof}
Since $n_*^2\in K^{\times g}$, Section~\ref{sec:kummer} gives
$n_*=a^{g/2}b^{g/4}$ with $a>0$ rational and $b$ squarefree,
where $b=1$ or $\Delta_b\mid g$. For $g=4$, the field $\Q(i)$
has no real quadratic subfield, so $b=1$ and the reduced integer
is a square of a squarefree integer. For general $4\mid g$,
suppose $b>1$. Set
$F=\Q(\sqrt b)\subset K$ and $M_0=F(\sqrt{a\sqrt b})$. Then
$KM_0/K$ is the nontrivial quadratic extension defining $\xi_*$,
so $M_0\cap K=F$. Let $\xi_0$ be the quadratic character of $F$
corresponding to $M_0/F$. Factoring the quotient
$\zeta_{KM_0}(s)/\zeta_K(s)$ over $K$ and over $F$ gives
\[
 L_K(s,\xi_*)=
 \prod_{\psi\in\widehat{\operatorname{Gal}(K/F)}}
           L_F(s,\xi_0\psi).
\]
Here the compositum is abelian over $F$, and each factor uses the
primitive character. All factors are entire by disjointness.

The nontrivial automorphism of $F/\Q$ fixes the characters $\psi$
under conjugation since $K/\Q$ is abelian. It sends $\xi_0$ to
$\xi_0\psi_i$, where $\psi_i$ corresponds to $F(i)/F$, since
$a\sqrt b$ goes to $-a\sqrt b$. As $i\in K$ and $F$ is real,
$\psi_i$ is a nontrivial character of $\operatorname{Gal}(K/F)$.
Conjugating the ideals in the Hecke series shows that the factors
indexed by $\psi$ and $\psi\psi_i$ are equal. Every zero of the
product then has even multiplicity, contradicting simplicity of
the exceptional zero. Thus $b=1$. Reducing exponents modulo $g$
gives the assertion since $g/2$ is even.
\end{proof}

We use the same cutoff $y$, exceptional character $\xi_*$ (if any)
and weight $w$ for both tails. When $m>y$ the correction has zero
expectation against every function of the truncated variables.
We then take $w=0$ before extending the model beyond $y$.
Set $Z=U(n_*)$ when $w>0$ and $Z=1$ otherwise.
We work with $S=S_+$ or $S_-$ of Section~\ref{sec:ratio}, and
use $r,u,v,I$ from \eqref{eq:saddle} for the variable in question.
By Lemma~\ref{lem:descent}, the substitution $U_p\mapsto-U_p$
for $S_-$ preserves $Z$ as well as the original law, including
the block at $p\mid g$. Following this substitution the two local
summands are $A_x$ and $B_x$ of Section~\ref{sec:ratio} at every
prime. In both cases the maximum occurs at the all-ones vector.

\head{A bound for products of signs}
Write $Z=\prod_{i=1}^l Z_i$ over the finitely many blocks meeting
$d$, with $Z_i\in\{1,-1\}$. Under any independent block law let
$a_i$ be the mean of $Z_i$ and put $q=1-w\prod_i a_i$. Then
\begin{align}
 Z-\prod_i a_i
  &=\sum_i (Z_i-a_i)\prod_{j<i}a_j\prod_{j>i}Z_j ,
       \label{eq:telescope}\\
 w\sum_i\left(\prod_{j<i}|a_j|\right)\E|Z_i-a_i|
  &\le 2w\left(1-\prod_i|a_i|\right)\le 2q .
       \label{eq:signmass}
\end{align}
Indeed $\E|Z_i-a_i|=1-a_i^2\le2(1-|a_i|)$. For $w=0$ we use the empty product.

\head{The tilted density}
In the remainder of this section put
\[
 B_r=\begin{cases}
 r^{1/(1+\sigma)}&\sigma<1,\\
 \log r+r/\log N&\sigma=1.
 \end{cases}
\]
In both cases $q(r)\gg\exp(-C B_r)$. For the first case this is
\eqref{eq:costprime}. At one we use directly the lower bound
$\gg\exp(-Cr/m)$ in its proof and $m\gg\log N$.
Use the tilted law
\[
 \dd\Prob_r^\circ=\frac{1-wZ}{q(r)}\dd\Prob_r.
\]
We claim that the density $p_r^\circ$ of $(S-u)/v$ under this law
satisfies
\begin{equation}\label{eq:tiltcorrect}
 \sup_x |p_r^\circ(x)-p_r(x)|\ll B_r/(rv).
\end{equation}
To prove it, use \eqref{eq:telescope} under $\Prob_r$ to expand
the difference of the two characteristic functions of $S$.
In the summand with index $i$ the centered factor satisfies
\[
 \big|\E_r[(Z_i-a_i)\e^{itS_i}]\big|
 \le |t|\,\operatorname{osc}(S_i)\E_r|Z_i-a_i|,
\]
where $S_i$ is the summand of the block and $\operatorname{osc}$
denotes its range. This follows by subtracting the phase at the
maximum. If the block is an ordinary prime with
$x=p^{-\sigma}\le A B_r/r$, the oscillation is $O(A B_r/r)$.
For all other blocks, including the fixed block, the gap from
the maximum gives $\E_r|Z_i-a_i|\ll\exp(-c A B_r)$ for large $r$.
There are $O(P+1)$ such blocks, with bounded oscillation. Their
total weight is negligible even after division by $q(r)$, since
$B_r\ge\log r$ and $A$ can be taken sufficiently large to save
any fixed power of $r$.

The remaining factors in each summand give the decay in
\eqref{eq:fourier}, with the factors $\prod_{j<i}|a_j|$ retained.
Indeed, apart from the one omitted block, each prime in $(Q,2Q]$
contributes an ordinary or a signed characteristic function.
For two independent copies of a signed factor, with signs
$\epsilon,\epsilon'$ and phase difference $h$ of modulus at most
one, we have $1-\epsilon\epsilon'\cos h\ge1-\cos h$.
The argument for \eqref{eq:fourier} therefore applies to either
choice. By \eqref{eq:signmass} we obtain
\[
 \left|\E_r^\circ\e^{itS}-\E_r\e^{itS}\right|
 \ll |t|\frac{B_r}{r}\exp(-c t^2Q^{1-2\sigma}/\log Q).
\]
The integral of $|t|$ times the exponential is $O(v^{-2})$ by
the two ranges following \eqref{eq:fourier}. Inverting and rescaling
proves \eqref{eq:tiltcorrect}.

For $\sigma<1$ we have
\[
 \frac{B_r}{rv}\asymp
 r^{-(1-\sigma)/(2\sigma(1+\sigma))}\sqrt{\log r}=o(1).
\]
At $\sigma=1$ impose $r\log r\le c'(\log N)^2$ for a sufficiently
small $c'>0$. Then
\[
 \epsilon_r:=\frac{B_r}{rv}
 \ll\frac{(\log r)^{3/2}}{\sqrt r}+\frac{\sqrt{r\log r}}{\log N}.
\]
In either case we can make $\epsilon_r=B_r/(rv)$ sufficiently small.

\head{The density near the origin}
For the endpoint we need a more precise estimate near the origin.
For either $\sigma<1$ or $\sigma=1$ we claim
\begin{equation}\label{eq:origin}
 |p_r^\circ(z)-p_r(z)|\ll \epsilon_r^2+\epsilon_r |z|.
\end{equation}
The term $\epsilon_r |z|$ follows by using
$|\e^{-itzv}-1|\le |tzv|$ in the inversion above. At zero we need
only the real part of the difference of the characteristic functions
of $(S-u)/v$. The range $|t|>r$ in the unscaled variable is
negligible by \eqref{eq:fourier} and the signed version just proved.

For precision write $h=tv$ and $Y_i=(S_i-\E_r S_i)/v$ for each
block. For $|h|\le rv$ put
\[
 C_i(h)=\E_r[(Z_i-a_i)\e^{ihY_i}],\qquad
 b_i=w\prod_{j<i}|a_j|.
\]
Then
\begin{equation}\label{eq:centerbounds}
 \sum_i b_i |C_i(h)|\ll q(r)|h|\epsilon_r,\qquad
 \sum_i b_i |\re C_i(h)|\ll q(r)h^2\epsilon_r^2 .
\end{equation}
The first bound follows as above. For the second use
$|\cos(hY_i)-1|\le h^2Y_i^2/2$, with $|Y_i|\ll A\epsilon_r$
on the blocks of small oscillation. On the other blocks
$|Y_i|\ll1/v$ and the same exponential bound absorbs this extra
power. Both estimates also hold for any sublist if the prefix
products start at its first index, $w$ is set to one in the
weights $b_i$, and $q(r)$ on the right is replaced by one.
Indeed the corresponding sum of weights in \eqref{eq:signmass}
is then bounded by two.

To track the signs left in the $i$th summand of
\eqref{eq:telescope}, put
\[
 F_i(h)=\prod_{B\ne i}\E_r\e^{ihY_B},\qquad
 D_i(h)=\E_r\left[\left(\prod_{j>i}Z_j\right)
                   \exp\left(ih\sum_{B\ne i}Y_B\right)\right].
\]
Here $B$ runs through all blocks and $j$ only through those meeting
$d$. Apply \eqref{eq:telescope} again, this time to $j>i$. The
new weights satisfy
\[
 \sum_{j>i}\left(\prod_{i<k<j}|a_k|\right)(1-a_j^2)
 \le 2\left(1-\prod_{j>i}|a_j|\right)\le2 .
\]
After deleting any two blocks, the primes in $(CP,2CP]$ still
supply a fixed proportion of the variance. Thus the signed Fourier
bound above and \eqref{eq:centerbounds} for the shorter list give
\begin{align*}
 \left|D_i(h)-F_i(h)\prod_{j>i}a_j\right|
 &\ll \e^{-ch^2}\sum_{j>i}\left(\prod_{i<k<j}|a_k|\right)|C_j(h)|\\
 &\ll |h|\epsilon_r\e^{-ch^2}.
\end{align*}
The Gaussian replacement in Lemma~\ref{lem:local}, now omitting
block $i$, gives
\[
 F_i(h)=\exp\left(-\tfrac12 h^2(1-\E_rY_i^2)\right)
              +O\left(\frac{|h|^3\e^{-ch^2}}{rv}\right).
\]
The main term is real. Consequently $|F_i(h)|\ll\e^{-ch^2}$ and
$|\im F_i(h)|\ll |h|^3\e^{-ch^2}/(rv)$.
Multiplying by $C_i(h)$,
summing and dividing by $q(r)$, we find that the absolute value
of the real part of the difference is
\[
 \ll \e^{-ch^2}\left(h^2\epsilon_r^2+
                  |h|^4\frac{\epsilon_r}{rv}\right).
\]
This is integrable with integral $O(\epsilon_r^2)$, proving
\eqref{eq:origin}.

\head{From the density to the probability}
The tilted density of $S$ is $O(1/v)$ also under
$\Prob_r^\circ$. Its first absolute moment is $O(y)$, since
$|S_y|\ll y$ and the terms above $y$ are independent of the
correction and have bounded tilted second moment by the local
expansion. Applying the argument of \eqref{eq:esseen} with
\eqref{eq:correctedmoment} and undoing the tilt gives
\begin{equation}\label{eq:singletail}
 \PX(S_\chi>u)=
 \frac{q(r)\e^{-I}}{rv\sqrt{2\pi}}
  \left(1+O\left(\epsilon_r^2+\frac1{rv}+\frac r{R^\sigma}\right)\right)
\end{equation}
for $r\to\infty$, $r\le cR^\sigma$, with the additional restriction
above at $\sigma=1$. Indeed in the integral of
Section~\ref{sec:tilt}, \eqref{eq:origin} at $z=h/(rv)$ gives
an integrated error $O(\epsilon_r^2+\epsilon_r/(rv))$ against
$\e^{-h}\dd h$ on $h>0$. Lemma~\ref{lem:local} contributes
$O(1/(rv))$. The smoothing error before division is
$O(q(r)\e^{-I}/(R^\sigma v))$, and the discarded mass is
negligible by $I\le c_1 M/2$ for a suitable $c_1>0$,
$q(r)\gg\exp(-C B_r)$ and $B_r=o(M)$. We choose the range
constants so that the relative error is at most $1/2$.

\head{Cancellation between the two corrections}
Now let $r$ be the upper saddle at $V$ and $s$ the lower saddle.
We have $s=r+O(1)$ by the model argument of
Section~\ref{sec:ratio}. Interpolate the exponent between
$rS_+$ and $sS_-$, with the sign change already made. The
interpolating probability law, denoted by $\Prob_\theta$, is a
product over blocks with exponential weights given at $p$ by
\[
 \exp\big((1-\theta)r A_x(U_p)+\theta sB_x(U_p)\big),
 \qquad 0\le\theta\le1.
\]
Write $q_\theta=1-w\E_\theta Z$. Uniformly in $\theta$ the
argument at the prime $m$ in \eqref{eq:costprime} gives
$q_\theta\gg\exp(-C B_r)$. Differentiating the finite product
defining $\E_\theta Z$ yields
\[
 \left|\frac{\dd}{\dd\theta}\log q_\theta\right|
 \le\frac w{q_\theta}\sum_i\left(\prod_{j<i}|a_j|\right)
    \operatorname{osc}(T_i)\E_\theta|Z_i-a_i|,
\]
where now $a_i=\E_\theta Z_i$ and $T_i$ is the sum of
$sB_x-rA_x$ over the block. By \eqref{eq:localdiff} the oscillation
at an ordinary prime is $O(rx^2+x)$, hence $O(B_r^2/r)$ if
$x\le A B_r/r$. The remaining blocks contribute negligibly as
above, since their oscillations are $O(r)$ and the exponential
gap is uniform in $\theta$. Integrating and using
\eqref{eq:signmass} proves
\[
 |\log q_-(s)-\log q_+(r)|\ll B_r^2/r ,
\]
with the subscripts indicating the two tails.

Finally take the logarithm of \eqref{eq:singletail} for the two
saddles. The proof of \eqref{eq:fine} now has the additional error
$O(\epsilon_r^2+B_r^2/r)$. In the strip this is
$O(1+r^{(1-\sigma)/(1+\sigma)})$, which is $o(P/(r(\log r)^k))$
for every fixed $k$ since $1/\sigma-1>(1-\sigma)/(1+\sigma)$.
Thus \eqref{eq:series} holds in the strip with $R=R_*$, and the
same division by \eqref{eq:Kpstrip} proves
Theorem~\ref{thm:primepaired}(i).

At one we have $r\asymp\e^\tau$ by \eqref{eq:redge}. Taking
$c_g$ small in part (ii) ensures $r\log r\le c'(\log N)^2$
for both saddles. In this range
\[
 \epsilon_r^2+B_r^2/r+r/R
 \ll_g \frac{(\log r)^3}{r}+\frac{r\log r}{(\log N)^2}
 \ll_g \tau^{-4}+\frac{\tau\e^\tau}{(\log N)^2}.
\]
Since $m_g=1$, repeating the calculation of \eqref{eq:ratio1}
with this error proves \eqref{eq:pairededge}.\hfill$\square$

\appendix
\section{A zero-density estimate for small heights}\label{sec:density}

The proof of Lemma~\ref{lem:short} needs a bound below $X$ by a
fixed power. This leaves some latitude in the length of the Dirichlet
polynomial used to detect zeros. We exploit it in the intermediate
estimates of Heath-Brown \cite{HB}, whose Theorem~3 gives the sharper
exponent $4(1-\alpha)$ at logarithmic heights for $\alpha\ge129/167$.

\begin{lemma}\label{lem:density}
Fix $B>0$ and $103/135<\alpha<1$. Put $T=(\log X)^B$ and let
$N(\alpha,T,\chi)$ count, with multiplicity, the zeros of
$L(s,\chi)$ with $\re s\ge\alpha$ and $|\im s|\le T$. Then
\[
 \sum_{q\le 2X}\ \sideset{}{^*}\sum_{\chi\bmod q}N(\alpha,T,\chi)
 \ll_{\alpha,B,\eps} X^{135(1-\alpha)/32+\eps}
\]
for every $\eps>0$, where the star restricts the sum to primitive
characters. In particular the sum is $O_{\alpha,B}(X^{1-\delta})$
for some $\delta>0$.
\end{lemma}

\begin{proof}
Write $Q=2X$, $D=Q^2T$, $\ell=\log(QT)$ and let $Z$ denote the sum
in the lemma. Use $\alpha$ for the abscissa denoted by $\sigma$ in
\cite{HB}. With a sufficiently small fixed $\eta>0$ put
\[
 Y=(QT)^{1/2+4\eta/(2\alpha-1)},\qquad U=Q^{135/64}.
\]
The zero detection in \cite[pp.~232--233, (4)--(6)]{HB} gives a
length $M$ in $[(QT)^\eta,\ell^2Y]$. Take the largest integer $b$
with $M^b\le U$ and set $W=M^b$. Since
$(\ell^2Y)^4\le U<(\ell^2Y)^5$ and $U\le(QT)^4$, the integer $a$
of \cite[(6)]{HB} is $4$. Thus $4\le b\ll_\eta 1$ and
\begin{equation}\label{eq:densitylength}
 Q^{27/16}=U^{4/5}\le U^{b/(b+1)}<W\le U.
\end{equation}
After subdividing the detected zeros so that ordinates belonging
to the same character are spaced by at least $\ell^4$, let $R$ be
the size of a largest class. This subdivision costs only a power
of $\ell$ by the standard zero count in unit intervals, as in
\cite[p.~236, \S4]{HB}. Hence $Z\ll(1+R)\ell^{O(1)}$.

For $W\ge D$, \cite[(7)--(8)]{HB} gives
$R\ll Q^{O(\eta)}(W+D)W^{1-2\alpha}\ll Q^{O(\eta)}W^{2-2\alpha}$.
Suppose then that $W<D$. In the dual sum in \cite[p.~237, (14)]{HB}
the terms outside the dual sum already give the desired estimate
after absorption of the $R^2$ term. If the dual sum is needed,
select a nonempty dyadic block $(N,2N]$ with
\[
 \tfrac12\le N\le 2^b\ell^6D/W.
\]
Here $N$ denotes only the block parameter in this proof. The choice
precedes the application of H\"older's inequality, so the moment
orders can depend on this block. Put $H=W^{4\alpha-3}$.
For fixed positive integers $k,j$, the inequalities immediately
preceding (18) and (20) in \cite[pp.~238--239]{HB} give
\begin{align}
 R&\ll Q^{O(\eta)}\bigl(W^{2-2\alpha}+(N/H)^k+D H^{-2k}\bigr),
 \label{eq:densityone}\\
 R&\ll Q^{O(\eta)}\bigl(W^{2-2\alpha}+(N/H)^k
      +\bigl(D/(NH)^k\bigr)^j+D H^{-2kj}\bigr).
 \label{eq:densitytwo}
\end{align}
For clarity, write $P$ for the further length in \cite[(19)]{HB},
so $P\ll D N^{-k}Q^{O(\eta)}$. The last term before (18) is
$R^{2-1/(4k)}D^{1/(4k)}W^{3/2-2\alpha}$ up to $Q^{O(\eta)}$.
If it dominates, division by $R^{2-1/(4k)}$ and raising to the
power $4k$ give $DW^{k(6-8\alpha)}=DH^{-2k}$. Before (20) the
corresponding term involving $P$ is
$R^{2-1/(2kj)}P^{1/(2k)}W^{3/2-2\alpha}$. Its contribution is
\[
 P^j W^{kj(3-4\alpha)}
 \ll Q^{O(\eta)}\big(DN^{-k}W^{k(3-4\alpha)}\big)^j
 = Q^{O(\eta)}\big(D/(NH)^k\big)^j .
\]
The last term of \eqref{eq:densitytwo} follows by replacing $k$
by $kj$ in the first calculation. These steps precede the choice
of $U$ on p.~239 of \cite{HB}. The terms proportional to $R^2$
absorbed in the derivation have factors $W^{1-2\alpha}$ or
$W^{3/2-2\alpha}N^{-1/2}$ apart from $Q^{O(\eta)}$, both small by
\eqref{eq:densitylength} and $\alpha>3/4$.

Set $\Delta=\alpha-103/135$, $n=\log N/\log Q$ and $z=\log H/\log Q$.
By \eqref{eq:densitylength},
\[
 W^{2-2\alpha}\le Q^{1-(135/32)\Delta},\qquad
 n\le 5/16+o(1),\qquad z\ge 7/80+(27/4)\Delta.
\]
Apart from $Q^{O(\eta)+o(1)}$, the other exponents of $Q$ in
\eqref{eq:densityone} are $k(n-z)$ and $2-2kz$. In
\eqref{eq:densitytwo} they are $k(n-z)$, $j(2-k(n+z))$ and
$2-2kjz$. The table gives their upper bounds at $z=7/80$, omitting
the $o(1)$ in the last row.
\[
\begin{array}{@{}lccc@{}}
\toprule
 \text{Range} & \text{Estimate} & (k,j) & \text{Exponents}\\
\midrule
 n\le 1/4 & \eqref{eq:densityone} & (6,\text{--}) & 39/40,\ 19/20\\
 1/4<n\le 23/80 & \eqref{eq:densitytwo} & (5,2) & 1,\ 5/8,\ 1/4\\
 n>23/80 & \eqref{eq:densitytwo} & (4,2) & 9/10,\ 1,\ 3/5\\
\bottomrule
\end{array}
\]
Each listed bound decreases by at least $27\Delta$ when $z$ is
increased by $(27/4)\Delta$. Consequently
$Z\ll Q^{1-(135/32)\Delta+O(\eta)+o(1)}$. Choosing $\eta$ sufficiently
small in terms of $\alpha$ and $\eps$ proves the assertion.
\end{proof}

\section{Zeros for orders three, four and six}\label{sec:qzeros}

For $g\in\{3,4,6\}$ let $\mathcal C$ be any of the three families
in Section~\ref{sec:intro}.
Write $\theta=\sigma_g$, so that
\[
 \theta=\begin{cases}
    7/10&g=3,6,\\
    5/7&g=4,\ \mathcal C=\mathcal F_4(X),\\
    2/3&g=4,\ \mathcal C=\mathcal T_4(X)\ \text{or}\ \mathcal P_4(X).
 \end{cases}
\]
The quadratic part of the conductor accounts for the two different
quartic thresholds.

\begin{lemma}\label{lem:qzeros}
For fixed $B>0$ and $\theta<\alpha<1$, let $T=(\log X)^B$ and
let $N(\alpha,T,\chi)$ count the zeros of $L(s,\chi)$ in
$\re s\ge\alpha$, $|\im s|\le T$, with multiplicity. Then
\[
 \#\{\chi\in\mathcal C:N(\alpha,T,\chi)>0\}
 \le \sum_{\chi\in\mathcal C}N(\alpha,T,\chi)
 \ll_{\alpha,B} X^{1-(\alpha-\theta)/2}.
\]
\end{lemma}

\begin{proof}
For a function $F$ of the character let
\[
 \|F\|_X^2=\frac1X\sum_{\chi\in\mathcal C}|F(\chi)|^2.
\]
This normalization gives $\|1\|_X\ll_\eps X^\eps$ by
Lemma~\ref{lem:average}. We write $n\sim M$ for $M<n\le2M$.

\head{Short sums}
We will show that for $1/2\le M\le X^{7/12}$ and arbitrary
complex coefficients
\begin{equation}\label{eq:qshort}
 \left\|\sum_{n\sim M}a_n\chi(n)\right\|_X
 \ll_\eps X^\eps M^\theta\left(1+\frac M{\sqrt X}\right)
                 \max_{n\sim M}|a_n|.
\end{equation}
For $1/2\le M\le X^{2/7}$ we will also use the sharper estimate
\begin{equation}\label{eq:veryshort}
 \left\|\sum_{n\sim M}a_n\chi(n)\right\|_X
 \ll_\eps X^\eps M^{1/2}\max_{n\sim M}|a_n|.
\end{equation}
We first restrict to squarefree integers, denoted by a superscript
$\flat$. We may suppose $(n,6)=1$ by splitting $n=em$, where
$e=(n,6)$, and using $|\chi(e)|\le1$ in each of the four sums.
Bounded lengths are immediate.

\head{Orders three and six}
For $g=3,6$ fix the local components at $2$ and $3$ and absorb
them into the coefficients. There are only boundedly many choices
by \eqref{eq:fullmass}. The remaining conductor lies in
$(Q,2Q]$ with $Q\asymp X$ and is coprime to $6$. Enlarge the sum
of squares to all primitive characters $\psi$ of such conductors
with $\psi^g=\chi_0$. Applying the last bound of Baier and Young
\cite[Theorems~1.4 and 1.5, (6)--(7)]{BY} and dividing by $X$ gives
\[
 \left\|\sum_{n\sim M}^{\flat}a_n\chi(n)\right\|_X^2
 \ll_\eps X^\eps
 \big(1+X^{-2/3}M^{5/3}+X^{-1}M^{12/5}\big)
 \sum_{n\sim M}^{\flat}|a_n|^2 .
\]
We use the sieve only with coefficients supported on $(n,6)=1$.
The condition $\psi^6=\chi_0$ in \cite[Theorem~1.5]{BY} allows
local components of different orders.
The two nonconstant terms in parentheses are
$M^{1/3}(M/\sqrt X)^{4/3}$ and $M^{2/5}(M/\sqrt X)^2$. Thus the
factor is $\ll M^{2/5}(1+M/\sqrt X)^2$ and is $O(1)$ when
$M\le X^{2/7}$.

\head{Order four}
The quartic large sieve in \cite[Lemma~2.10]{GZ} requires
$\chi^2$ to be primitive. This condition need not hold in
$\mathcal F_4(X)$, since squaring removes the quadratic local
components. For this family write the conductor as $2^euv$, where
$u$ is the product of odd primes at which the local component has
order four, and $v$ the corresponding product for order two.
The odd part is squarefree and $2^e\in\{1,4,8,16\}$. Fix the
component at $2$ and restrict to $u\sim U$, $v\sim V$, allowing
the singleton $1$ in either range. Thus $UV\asymp X$.
Fixing the quadratic component, we absorb it and the component at
$2$ into the coefficients. The character of conductor $u$ has
primitive square. We can therefore enlarge the outer sum of
squares to the family of Gao and Zhao \cite[Lemma~2.10]{GZ}.
There are $O(V)$ possible quadratic components. With the factor
$1/X$ included, the resulting bound for this part of
$\|\sum_{n\sim M}^{\flat}a_n\chi(n)\|_X^2$ is
\[
 \ll_\eps X^\eps\sum_{n\sim M}^{\flat}|a_n|^2
 \min\left\{
 \begin{aligned}
 &U^{1/4}+U^{-1/2}M,\quad U^{1/6}+U^{-1/3}M,\\
 &1+U^{-2/3}M^{5/3}+U^{-1}M^{7/3}
 \end{aligned}\right\}.
\]
Here we have retained three of the four estimates in that lemma.
Alternatively, fix the component at $u$, for which there are
$O_\eps(UX^\eps)$ choices in the block. The varying character is
the Jacobi symbol $(\cdot/v)$. Heath-Brown's quadratic large sieve
\cite{HBquad} gives the same bound with $1+M/V$ in place of the
minimum. In both applications we drop the restrictions $(u,v)=1$
and $X<2^euv\le2X$ only after fixing the complementary component.
For $u=1$ we use the quadratic estimate, and for $v=1$ the
quartic estimate.

The bounds used for the full family are as follows. Each factor
is $O(M^{3/7})$.
\[
\begin{array}{@{}ll@{}}
 \toprule
 \text{Range}&\text{Factor}\\
 \midrule
 U\ge M^2 &1+U^{-2/3}M^{5/3}+U^{-1}M^{7/3}\\
 M^{12/7}\le U<M^2&U^{1/6}+U^{-1/3}M\\
 M^{8/7}\le U<M^{12/7}&U^{1/4}+U^{-1/2}M\\
 U<M^{8/7}&1+M/V\\
 \bottomrule
\end{array}
\]
In the last line $V\gg X/M^{8/7}\ge M^{4/7}$. In the two middle
lines the exponent $3/7$ occurs at $U=M^{12/7}$, where
$U^{-1/3}M=U^{1/4}$. For $\mathcal T_4$ and $\mathcal P_4$ we have
$u=q_\chi$ and $v=1$. The last of the three quartic bounds, used
directly with $U=X$, is
\[
 1+X^{-2/3}M^{5/3}+X^{-1}M^{7/3}
 \ll M^{1/3}\left(1+\frac M{\sqrt X}\right)^2.
\]
For $M\le X^{2/7}$ we can do better in the full family. If
$U\ge M^{5/2}$ then $1+U^{-2/3}M^{5/3}+U^{-1}M^{7/3}\ll1$.
Otherwise $V\gg X/M^{5/2}\ge M$ and $1+M/V\ll1$. In the other
two quartic families the same improvement follows directly from
the bound with $U=X$.

\head{Removing the squarefree restriction}
Summing the dyadic conductor blocks, restoring the factors at
$2$ and $3$ and allowing a change in $\eps$, we obtain for
$g=3,4,6$
\[
 \left\|\sum_{n\sim M}^{\flat}a_n\chi(n)\right\|_X^2
 \ll_\eps X^\eps M^{2\theta-1}\left(1+\frac M{\sqrt X}\right)^2
           \sum_{n\sim M}^{\flat}|a_n|^2 .
\]
For $M\le X^{2/7}$ the factor $M^{2\theta-1}(1+M/\sqrt X)^2$
can be replaced by one. Write $n=d^2m$ with $m$ squarefree.
For each $d\le\sqrt{2M}$ apply these bounds at length $M/d^2$
to the coefficients $a_{d^2m}$, using $|\chi(d^2)|\le1$. The
triangle inequality and $\sum_{d\ge1}d^{-2\theta}<\infty$ give
\eqref{eq:qshort}. For \eqref{eq:veryshort} the resulting sum
$\sum_{d\le\sqrt{2M}}1/d$ is absorbed into $X^\eps$.

\head{The part beyond the square root of the conductor}
Choose $\theta<\alpha_0<\alpha$ and put $\Delta=\alpha_0-\theta$.
We work uniformly for
\[
 s=\beta+it,\qquad \alpha_0\le\beta\le5/4,\qquad
 |t|\le(\log X)^B+1.
\]
Take a smooth function $W$ on $[0,\infty)$ equal to one on
$[0,1]$ and zero on $[2,\infty)$. Put
\[
 P(s,\chi)=\sum_{n\ge1}\frac{\chi(n)}{n^s}W(n/\sqrt X).
\]
We claim that
\begin{equation}\label{eq:qtail}
 \|L(s,\chi)-P(s,\chi)\|_X\ll_{\eps,B} X^{-\Delta/2+\eps}.
\end{equation}
Telescope the weight $1-W(n/\sqrt X)$ using
$W(n/(2M))-W(n/M)$ with $M=2^j\sqrt X$, $j\ge0$. This is valid by
partial summation since each character is nonprincipal and $\beta>0$.
Let $h_s(x)=x^{-s}(W(x/2)-W(x))$ for $x>0$ and zero otherwise.
With $\widehat h(\xi)=\int_{\R}h(x)\e^{-2\pi i x\xi}\dd x$,
Poisson summation for the primitive character of conductor $q=q_\chi$
expresses the block as
\[
 \frac{\tau(\chi)M^{1-s}}q\sum_{k\ne0}
       \overline{\chi(k)}\,\widehat h_s(kM/q),
 \qquad |\tau(\chi)|=\sqrt q .
\]
For either sign of $k$ and $|k|\sim H$, repeated integration by
parts bounds the weight and $H$ times its first derivative in $k$ by
\[
 O_{A,B,\eps}\big(X^\eps(1+HM/X)^{-A}\big).
\]
The weight depends on $\chi$ through $q$. For positive $k$ write
$A_\chi(u)=\sum_{H<k\le u}\overline{\chi(k)}$. Partial summation
for each $\chi$ and the integral triangle inequality bound the norm
of the weighted sum by
\[
 \ll X^\eps(1+HM/X)^{-A}
 \left(\|A_\chi(2H)\|_X+
       \frac1H\int_H^{2H}\|A_\chi(u)\|_X\dd u\right).
\]
The negative frequencies have the same bound, since $|\chi(-1)|=1$.
At each fixed endpoint we can apply \eqref{eq:qshort} by setting
the unused coefficients to zero and taking conjugates. Hence for $H\le X^{7/12}$ the
contribution to the norm is
\[
 \ll X^\eps\frac{M^{1-\beta}}{\sqrt X}
 H^\theta\left(1+\frac H{\sqrt X}\right)(1+HM/X)^{-A}.
\]
Since $M\ge\sqrt X$, the extra factor is at most $1+HM/X$. For
$H>X^{7/12}$ the trivial bound $O(X^\eps H)$ for the norm of
the character sum suffices. Indeed $HM/X\ge X^{1/12}$, so these
blocks contribute $O(X^{-10})$ in total on taking $A=200$.
Summing first over dyadic $H$ in the other blocks gives
\[
 \ll X^\eps X^{\theta-1/2} M^{1-\beta-\theta}.
\]
As $\beta+\theta>1$, summing over $M\ge\sqrt X$ gives
$O(X^{(\theta-\beta)/2+\eps})$, proving \eqref{eq:qtail}.

\head{A shorter approximation and a sixth moment}
We use a cutoff $Y$ that leaves room for a mollifier of length $Z$.
For $0<\eta<1/6$ put
\[
 Z=X^\eta,\qquad Y=\sqrt X/Z,\qquad
 P_Y(s,\chi)=\sum_{n\ge1}\frac{\chi(n)}{n^s}W(n/Y),\qquad
 M_Z(s,\chi)=\sum_{d\le Z}\frac{\mu(d)\chi(d)}{d^s}.
\]
The difference $P-P_Y$ is supported on $Y<n\le2\sqrt X$.
On each dyadic interval \eqref{eq:qshort} bounds its norm by
$O(X^\eps M^{-\Delta})$. Together with \eqref{eq:qtail} this gives
\[
 \|L-P_Y\|_X\ll X^\eps Y^{-\Delta}.
\]
Also $M_Z^3$ has length $Z^3\le\sqrt X$ and the coefficient of
$\chi(n)n^{-s}$ is bounded by the ternary divisor function.
Summing \eqref{eq:qshort} over dyadic intervals, we get
\[
 \frac1X\sum_{\chi\in\mathcal C}|M_Z(s,\chi)|^6
   =\|M_Z^3\|_X^2\ll X^\eps .
\]
Here and below we decrease $\eps$ in the individual estimates when
necessary. H\"older's inequality with exponents $4/3$ and $4$ yields
\begin{equation}\label{eq:holdertail}
 \frac1X\sum_{\chi\in\mathcal C}|(L-P_Y)M_Z|^{3/2}
 \le \|L-P_Y\|_X^{3/2}\|M_Z^3\|_X^{1/2}
 \ll X^\eps Y^{-3\Delta/2}.
\end{equation}

In $P_YM_Z-1$ the coefficient of $\chi(n)n^{-s}$ is
\[
 \sum_{\substack{d\mid n\\ d\le Z}}\mu(d)
       W\left(\frac{n}{dY}\right)-\one_{n=1}.
\]
It vanishes for $n\le Z$ since $Z<Y$, and also for $n>2YZ=2\sqrt X$.
The remaining coefficients are $O_\eps(n^\eps)$. Using
\eqref{eq:veryshort} up to $X^{2/7}$ and \eqref{eq:qshort} above
this point gives
\begin{align}
 \|P_YM_Z-1\|_X
 &\ll X^\eps\left(
   \sum_{Z/2\le M\le X^{2/7}}^{\rm dyadic}M^{1/2-\alpha_0}
   +\sum_{X^{2/7}<M\le 2\sqrt X}^{\rm dyadic}M^{-\Delta}\right)
 \notag\\
 &\ll X^\eps\big(Z^{1/2-\alpha_0}+X^{-2\Delta/7}\big).
 \label{eq:mollshort}
\end{align}

\head{Counting zeros}
Write $h=\alpha-\theta$. Choose $\eta<1/6$ and
$\theta<\alpha_0<\alpha$ so that
\[
 \min\left\{\tfrac32(\tfrac12-\eta)\Delta,\
         2\eta(\alpha_0-\tfrac12),\ \tfrac47\Delta\right\}>\tfrac h2 .
\]
Indeed at $\eta=1/6$ and $\alpha_0=\alpha$ the first entry is $h/2$.
The second is $(\alpha-1/2)/3>h/2$ since $\alpha<1\le3\theta-1$,
and the third is $4h/7$. First decrease $\eta$ slightly, then
decrease $\alpha_0$ slightly. All three inequalities are now strict.
Taking $\eps$ sufficiently small in \eqref{eq:holdertail} and the
square of \eqref{eq:mollshort}, we obtain, for some $\delta>0$,
\[
 \frac1X\sum_{\chi\in\mathcal C}
 \left(|(L-P_Y)M_Z|^{3/2}+|P_YM_Z-1|^2\right)
 \ll X^{-h/2-\delta}
\]
uniformly in the rectangle specified above.

At a zero $\rho$ counted by the lemma,
$(L-P_Y)M_Z+(P_YM_Z-1)=-1$, so at least one of the two moduli is
at least $1/2$. Both powers in the last display are subharmonic.
Choose one zero per exceptional character and integrate over a disc
of fixed radius $0<r_0<\min(\alpha-\alpha_0,1/4)$ about that zero.
The disc lies in the common rectangle since $\re\rho\le1$.
The mean-value inequality gives a lower bound $\pi r_0^2/4$ for
the integral of the sum of the two powers. Enlarging each disc
to the rectangle and summing over characters gives
$O(X^{1-h/2-\delta}(T+1))$ exceptional characters.

Finally, each character contributes $O((T+1)\log X)$ zeros
with multiplicity. Indeed, discs of radius $3/2$ centred at
$2+ik$ for integers $|k|\le T+1$ cover the region
$\alpha\le\re s\le1$, $|\im s|\le T$, since $\alpha>2/3$.
On the concentric discs of radius $7/4$, partial summation and
the trivial bound $q_\chi$ for character sums give
$|L(s,\chi)|\ll X(T+3)$. At the centres the Euler product gives
$|L(2+ik,\chi)|\gg1$. Jensen's formula therefore bounds the
number of zeros in each smaller disc by $O_B(\log X)$. Absorbing
$(T+1)^2\log X$ into $X^\delta$ proves the lemma.
\end{proof}

\clearpage
\phantomsection
\bigskip
\noindent\begin{minipage}{\linewidth}\small
\paperaddress\par
\smallskip\textit{Email}\quad\href{mailto:\paperemail}{\texttt{\paperemail}}
\end{minipage}
\end{document}